\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=160mm,textheight=241mm,headheight=14pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{tikz,fancyhdr}
\definecolor{ink}{HTML}{173444}
\definecolor{teal}{HTML}{006663}
\definecolor{ochre}{HTML}{A54B20}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{
  pdftitle={Lee--Yang Zeros, Mixing Times, and Optimal Update Frequencies for Ising Glauber Dynamics},
  pdfauthor={Yusuke Watanabe},
  pdfsubject={Extremal mixing times of ferromagnetic Ising heat baths},
  pdfkeywords={Markov chain Monte Carlo, MCMC, random-scan Gibbs sampling, Ising model, Lee--Yang zeros, mixing time}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\DeclareMathOperator{\atanh}{arctanh}
\DeclareMathOperator{\dist}{dist}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\HH}{\mathcal H}

\newcommand{\tv}{\mathrm{TV}}
\newcommand{\nb}{\leadsto}
\newcommand{\tail}{\mathrm{o}}
\newcommand{\headv}{\mathrm{h}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\allowdisplaybreaks[1]
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diag}{diag}
\newcommand{\tu}{T_{\mathrm{u}}}
\newcommand{\topt}{T_*}
\newcommand{\tpre}{T_{\mathrm{pre}}}
\newcommand{\trel}{T_{\mathrm{rel}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\title{Lee--Yang Zeros, Mixing Times,\\
and Optimal Update Frequencies\\
for Ising Glauber Dynamics}
\author{Yusuke Watanabe}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
    {\fontsize{18}{21.5}\selectfont\bfseries\color{ink}\@title\par}
    \vspace{7pt}
    {\large\color{ink}\@author\par}
  \end{center}%
  \thispagestyle{plain}}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
Consider zero-field Ising ferromagnets of maximum degree at most
\(\Delta\), with \(\Delta\ge3\) fixed and \(\tanh J_e\le1/(\Delta-1)\).
The first Lee--Yang zero determines the mixing time of uniform
Glauber dynamics up to logarithmic factors. We determine the largest
speedup at a given zero when each update draws a site independently
from a fixed distribution. Let \(\tu\) and \(\topt\) be the total variation mixing
times for uniform and optimal selection on \(n\) vertices. If the
first zero in a uniform field is \(\ii\theta\) and \(\ell=\log(2n)\), then
\[
 \frac{\tu}{\topt}\lesssim
       \frac{\log(1+n\ell\,\theta^2)}{\ell\,\theta^{2/3}}.
\]
For \(\Delta=3\) this bound is sharp at every attainable \(\theta\).
In this class the maximal gain has order \(n^{1/3}\ell^{-2/3}\).
Writing \(V\) for the variance of the total spin, we also obtain
sharp bounds \(\max\{V,n\ell\}\lesssim\topt\lesssim V\log(2+n^3/V^2)\).
Even on a single connected cubic graph with both \(\theta\) and \(V\)
fixed exactly, \(\topt\) can vary by a factor of order \(\log n\).
The examples distribute the variance among different numbers of
regions. For a class of partitions with bounded interfaces, we express
the optimal time in terms of the Shannon entropy of the regional
shares of the variance.

\end{abstract}
\section{Introduction}\label{sec:introduction}

We construct two Ising ferromagnets on the same connected cubic graph
with the same first Lee--Yang zero. In one, changing the update
frequencies speeds up mixing by a factor of order
\(n^{1/3}/(\log n)^{2/3}\), the largest possible under the cubic
tree-uniqueness bound \(\tanh J_e\le1/2\). In the other, uniform
updates are already optimal up to a constant factor.

At each step the Markov chain Monte Carlo (MCMC) sampler draws a vertex
independently from a fixed distribution and resamples its spin given
the others. For all sufficiently large \(n=4N\), both models have
first zero \(\ii(n\ell)^{-1/2}\) in a uniform field, where
\(\ell=\log(2n)\). Put \(x=(n\ell)^{1/3}\).

\newcommand{\regionchain}[1]{%
  \begin{tikzpicture}[x=1mm,y=1mm,baseline=-2mm,draw=ink,line width=.53pt]
    \draw[rounded corners=2mm] (0,0) -- (40,0) -- (40,-6.2)
      -- (0,-6.2) -- cycle;
    \foreach \j in {1,...,5} {
      \ifnum\j>#1
        \filldraw[fill=white,draw=ink,line width=.7pt]
          ({7.5*\j-2.5},0) circle[radius=2.8mm];
      \else
        \filldraw[fill=teal!60,draw=teal,line width=.85pt]
          ({7.5*\j-2.5},0) circle[radius=2.8mm];
      \fi
    }
    \foreach \x in {4,8,12,16,24,28,32,36}
      \filldraw[fill=white] (\x,-5.1) -- ++(1.1,-1.1) -- ++(-1.1,-1.1)
        -- ++(-1.1,1.1) -- cycle;
    \fill[white] (18,-7) rectangle (22,-5.4);
    \foreach \x in {18.8,20,21.2} \fill[ink] (\x,-6.2) circle[radius=.23mm];
  \end{tikzpicture}%
}
\begin{table}[!ht]
\centering
\small
\renewcommand{\arraystretch}{1.19}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
 & \textbf{One active region} & \textbf{All \(K\) regions active}\\[3pt]
 & \regionchain{1} & \regionchain{5}\\
\addlinespace[3pt]
\midrule
Variance \(V\) of the total spin & \(n\ell\) & \(nx\)\\
Uniform random scan \(\tu\) & \(nx\) & \(nx\ell\)\\
Optimal random scan \(\topt\) & \(n\ell\) & \(nx\ell\)\\
\addlinespace[2pt]
Speedup \(\tu/\topt\) & \(x/\ell\) & \(1\)\\
\bottomrule
\end{tabular*}
\caption{Orders of magnitude on the same cubic graph at the same first zero.}
\label{tab:scans}
\end{table}

Circles represent \(K\asymp n/x^2\) regions of size \(\asymp x^2\),
with strong internal couplings in shaded circles and weak ones
in white circles. Diamonds represent four-vertex pieces. On the left,
giving half the updates to the active region suffices to mix in
order \(n\ell\) steps.

The first zero fixes the uniform mixing time up to logarithmic
factors (Theorem~\ref{thm:uniform}). Table~\ref{tab:scans} shows
how much the optimal time can still vary at that zero.

\subsection{Model and main results}

Let \(G\) be a finite loopless graph on \([n]\), \(n\ge1\), with
parallel edges counted separately. We write
\[
 Z(h)=\sum_{\sigma\in\{-1,1\}^n}
       \exp\!\left(\sum_{e=\{i,j\}}J_e\sigma_i\sigma_j+hM\right),
  \qquad M=\sum_i\sigma_i .
\]
Fix an integer \(\Delta\ge3\). We assume
\begin{equation}\label{eq:tree}
   \deg(i)\le\Delta,\qquad 0\le t_e:=\tanh J_e\le\frac{1}{\Delta-1}.
\end{equation}
We delete zero-weight edges. The upper endpoint is the uniqueness
threshold of the infinite \(\Delta\)-regular tree.

For a positive probability vector \(p\), let \(T(p)\) be the worst-case
total variation mixing time to distance \(1/4\) from the zero-field
Gibbs law \(\mu\) under independent draws from \(p\). We count single
updates, excluding the cost of finding \(p\). Write \(\tu=T(\one/n)\)
and \(\topt=\inf_p T(p)\), with \(\one\) the all-ones vector. Set
\[
 \theta=\min\{t>0:Z(\ii t)=0\},\qquad X=\theta^{-2/3},\qquad
 V=\Var_\mu M,\qquad \ell=\log(2n).
\]
By Theorem~\ref{thm:uniform}, \(X\) is comparable to the largest
local susceptibility and \(\tu\) is of order \(nX\) up to logarithmic
factors. All logarithms are natural. Unless otherwise stated, comparison
constants depend only on \(\Delta\).

\begin{mainthm}[Speedup at fixed \(\theta\)]\label{thm:gain}
Under \eqref{eq:tree},
\begin{equation}\label{eq:gain}
   \frac{\tu}{\topt}\lesssim F_n(X),\qquad
   F_n(x)=\frac{x}{\ell}\log\!\left(1+\frac{n\ell}{x^3}\right).
\end{equation}
For \(\Delta=3\) and all sufficiently large \(n\), the supremum of
\(\tu/\topt\) at any attainable value \(X=x\) is comparable to \(F_n(x)\).

More precisely, there is an absolute \(c_0>0\) such that for every
sufficiently large \(n=4N\) and every real \(1\le x\le c_0\sqrt n\),
there is a connected simple cubic cover of \(K_4\) with the following
property. For every \(1\le y\le F_n(x)\) one can choose positive
couplings on this graph satisfying \eqref{eq:tree} with \(\Delta=3\) so that
\[
            \theta=x^{-3/2}\quad\text{and}\quad \tu/\topt\asymp y .
\]
The comparison constants are uniform in \(n,x,y\).
\end{mainthm}

A cover of \(K_4\) has four vertex classes joined pairwise by perfect
matchings. Weights may vary within a matching. Theorem~\ref{thm:var}
also fixes \(V\).

\begin{mainthm}[Optimal mixing at fixed variance]\label{thm:var}
Under \eqref{eq:tree},
\begin{equation}\label{eq:var}
     \max\{V,n\ell\}\lesssim \topt\lesssim V\log(2+n^3/V^2).
\end{equation}
For \(\Delta=3\) and all sufficiently large \(n\), both bounds are
sharp up to constants at every attainable value of \(V\).

There are absolute constants \(\lambda>1\) and \(c_1>0\) such that,
for all sufficiently large \(n=4N\) and \(n^{1/3}\le x\le c_1\sqrt n\),
there is a connected simple cubic cover of \(K_4\) on which, for each
\(1\le z\le\log(2+n^3/x^6)\), one can choose the edge weights \(t_e\)
from \(\{1/200,s,t\}\) for some \(s,t\in[1/200,1/2]\) so that
\[
   \theta=x^{-3/2},\qquad V=\lambda x^3,\qquad
   \tu\asymp nx,\qquad \topt\asymp n\ell+x^3 z .
\]
The comparison constants are uniform in \(n,x,z\).
\end{mainthm}

\subsection{Consequences of the two extremal bounds}

In each theorem the graph may depend on \(n,x\). Only the couplings
change with the desired speedup or mixing time. In the construction for
Theorem~\ref{thm:var} the edges joining regions have fixed weight \(1/200\), small enough
for Lemma~\ref{lem:cross}. No weight tends to zero with \(n\).
Table~\ref{tab:scans} illustrates the two extremes of
Theorem~\ref{thm:gain} at \(x=(n\ell)^{1/3}\). Writing \(d=n\ell/x^3\) gives
\[
 F_n(x)=\frac{n^{1/3}}{\ell^{2/3}}\frac{\log(1+d)}{d^{1/3}}.
\]
The last factor tends to zero at either end of the positive half-line.
A gain of maximal order therefore requires
\(\theta\asymp(n\ell)^{-1/2}\). It also requires \(V\asymp n\ell\),
as we show in Section~\ref{sec:times}.

Theorem~\ref{thm:var} gives a different pair of examples at this
same \(x=(n\ell)^{1/3}\). With
\(\theta=(n\ell)^{-1/2}\) and \(V=\lambda n\ell\) fixed, the optimal
time ranges from order \(n\ell\) to order \(n\ell^2\). The uniform
time stays of order \(nx\) throughout.

\paragraph{Accuracy of prediction.}
Any estimate based only on the unweighted graph, \(\theta\) and \(V\)
takes the same value on these examples. It must therefore err by a
factor of at least \(c\sqrt{\ell}\) on one of them. This order is
optimal. Since \(V\ge n\), \eqref{eq:var} gives
\(V\lesssim\topt\lesssim V\ell\), so \(V\sqrt{\ell}\) always estimates
\(\topt\) within a factor \(O(\sqrt{\ell})\).

\paragraph{Where the logarithm comes from.}
At the same total variance, the slow fluctuations may be concentrated
in one region or spread over many regions. In Theorem~\ref{thm:var}
we tune the weights in one large region and in \(k\) smaller ones.
The smaller regions have variances of order \(x^3/k\) each.
Their joint contribution to the mixing time has order \(x^3\log(2k)\).
To allow several choices of \(k\) on the same graph we include groups
of different sizes and couple the unused groups weakly. A group
uses order \(x^2 k^{1/3}\) vertices, which explains the scale
\(n^3/x^6\) in the theorem. Two continuous parameters suffice to
meet the zero and variance constraints simultaneously.

\subsection{Two statistics of the Lee--Yang zeros}

The characteristic function \(Z(\ii t)/Z(0)=\E_\mu e^{\ii t M}\)
records the law of \(M\).
Write \(Z(h)=e^{nh}P_G(e^{-2h})\). By the Lee--Yang circle theorem
\cite{LY}, the \(n\) roots of \(P_G\), counted with multiplicity, have
the form \(e^{2\ii s_j}\) with \(-\pi/2<s_j\le\pi/2\).
Two statistics of these roots will play different roles.
\begin{equation}\label{eq:zeros}
   \theta=\min_j |s_j|,\qquad
   V=\Var_\mu M=(\log Z)''(0)=\sum_{j=1}^n\frac{1}{\sin^2 s_j}.
\end{equation}
The last equality follows by differentiating the factorization of \(P_G\).
By conjugate symmetry the first positive imaginary zero is \(\ii\theta\).
It identifies the largest summand in the variance.
The ratio
\[
       B=V\sin^2\theta=\sum_j\frac{\sin^2\theta}{\sin^2s_j}
       \quad\text{lies in }[1,n].
\]
Taking \(k\) disjoint copies of a graph leaves \(\theta\) fixed and
multiplies both \(V\) and \(B\) by \(k\).

Write \(C=\Cov_\mu(\sigma)\), \(\chi_i=\sum_j C_{ij}\) and
\(\kappa=\|C\|_{2\to2}\). The local susceptibility \(\chi_i\) measures
the response of spin \(i\) to a uniform field. In particular,
\(\sum_i\chi_i=V\).

\begin{mainthm}[Uniform updates]\label{thm:uniform}
Under \eqref{eq:tree}, with \(X=\theta^{-2/3}\),
\[
  \max_i\chi_i\asymp X,\qquad
  \frac{nX}{\log(2+B)}\lesssim \tu
       \lesssim nX\log(2+B)\lesssim n V^{1/3}.
\]
In particular,
\[
  \tu\asymp n^{3/2}
  \quad\Longleftrightarrow\quad V\asymp n^{3/2}
  \quad\Longleftrightarrow\quad \theta\asymp n^{-3/4}.
\]
\end{mainthm}

Thus \(\theta=n^{-\gamma+o(1)}\) implies \(\tu=n^{1+2\gamma/3+o(1)}\),
and bounded \(B\) gives \(\tu\asymp nX\). Independent spins have
\(\theta=\pi/2\), \(B=n\) and \(\tu\asymp n\log n\). The logarithm
can also be necessary as \(\theta\to0\). For \(k\) disjoint copies of an
\(m\)-vertex graph with variance \(\asymp m^{3/2}\) per copy, \(B\asymp k\)
and Theorem~\ref{thm:regions} gives \(\tu\ge\topt\asymp nX\log(2+B)\).

\subsection{Choosing the update frequencies}

At equilibrium the mean squared change of \(f^\top\sigma\) in one
step is at most \(2\sum_i p_i f_i^2\). For \(D_p=\diag(p_i)\), define
\[
     L(p)=\sup_{f\ne0}
       \frac{\Var_\mu(\sum_i f_i\sigma_i)}{\sum_i p_i f_i^2}
       =\|D_p^{-1/2} C D_p^{-1/2}\|_{2\to2}.
\]
For a uniform scan, \(L(\one/n)=n\kappa\).

\begin{mainthm}[Arbitrary fixed frequencies]\label{thm:scan}
Under \eqref{eq:tree}, for every positive probability vector \(p\),
the inverse spectral gap \(\trel(p)\) and the mixing time satisfy
\[
 L(p)\le \trel(p)\lesssim L(p),\qquad
 L(p)\lesssim T(p)\lesssim L(p)\log(2n)
\]
with constants independent of \(p\). The unique minimizer of \(L\) is
\(p^\chi_i=\chi_i/V\), and \(L(p^\chi)=V\). Moreover,
\begin{equation}\label{eq:opt}
     \max\{V,n\log(2n)\}\lesssim \topt
           \le T(p^\chi)\lesssim V\log(2n).
\end{equation}
\end{mainthm}

Up to logarithmic factors, Theorems \ref{thm:uniform}
and~\ref{thm:scan} identify the speedup \(\tu/\topt\) with the ratio
of the largest local susceptibility to its spatial average,
\[
              \frac{nX}{V}\asymp
                 \frac{\max_i\chi_i}{n^{-1}\sum_i\chi_i}.
\]

Section~\ref{sec:uniform-examples} gives connected cubic examples
where \(p^\chi\) is within a constant factor of optimal for relaxation
yet takes order \(\log n\) times as long to mix as the uniform scan.
A positive fraction of sites get only \(O(1/V)\) of the updates each,
leaving a detectable bias from all plus for order \(V\log n\) steps.

Mixing \(p^\chi\) equally with the uniform law gives the upper bound
in \eqref{eq:var} (Section~\ref{sec:universal}). Dependent choices
made in advance allow a gain of order \(n^{1/3}\)
(Corollary~\ref{cor:pre}). Appendix~\ref{app:walk} uses walks to choose
frequencies without computing the \(\chi_i\). Under its unit costs,
an exact sample takes expected work \(O(V\ell^3)\) including preprocessing.

\subsection{The logarithmic cost of mixing many regions}

Partition the vertices into nonempty regions \(R_1,\ldots,R_q\).
In the simple graph \(Q\) on regions, two regions are adjacent if
an edge joins them. Put
\[
     v_j=\Var_\mu\!\left(\sum_{i\in R_j}\sigma_i\right),
     \qquad W=\sum_jv_j,\qquad \alpha_j=v_j/W.
\]
We compute \(v_j\) in the full system. Correlations between regions can make \(V>W\).

\begin{mainthm}[Regional variances]\label{thm:regions}
Assume \eqref{eq:tree}. Suppose each region has at most \(d_\partial\) vertices
with a neighbor outside it,
every ball of radius \(r\) in \(Q\) contains at most \(K(1+r)^b\)
regions, and \(v_j\ge c |R_j|^{3/2}\) for every \(j\), with fixed
\(d_\partial,K,b\) and \(c>0\). Then \(V\asymp W\) and
\begin{equation}\label{eq:regions}
   \topt\asymp \sum_{j=1}^q v_j\log\frac{eW}{v_j}
     = W\bigl(1+H(\alpha)\bigr),\qquad
    H(\alpha)=\sum_{j=1}^q\alpha_j\log\frac1{\alpha_j}.
\end{equation}
The comparison constants may also depend on \(d_\partial,K,b,c\).
\end{mainthm}

If \(k\) regions each account for a fraction of order \(1/k\) of
\(W\), they contribute order \(W\log(e k)\) to \eqref{eq:regions}.
This holds even when the regions are dependent.
The lower bound holds for arbitrary disjoint regions with bounded
interfaces. The growth and variance assumptions enter the upper bound.

The local susceptibilities give a way to estimate the cost without
finding the regions. Set
\[
 \mathcal L=\sum_i\chi_i\bigl(1+\log^+(V/\chi_i^3)\bigr),
 \qquad \log^+ u=\max\{0,\log u\}.
\]
Under the hypotheses of Theorem~\ref{thm:regions},
\(\topt\asymp\mathcal L\) (Corollary~\ref{cor:local}).
Without any partition assumption, Proposition~\ref{prop:local}
still gives \(\topt\lesssim\mathcal L\log(2+\log(2n))\).

\subsection{Scope and organization}

Keep the degree bound. On each edge choose \(s_e\) with
\(0\le t_e\le s_e\) and \(0<s_-\le s_e\le s_+<1\), using the same
value in both orientations. Write \(e\leadsto f\) when \(f\) continues
the directed edge \(e\) without immediately reversing it. We may replace
\eqref{eq:tree} by the existence of directed edge weights
\(1\le r_e\le A\) satisfying
\begin{equation}\label{eq:nb}
                 \sum_{f:e\leadsto f}s_f r_f\le r_e .
\end{equation}
This condition controls the growth of non-backtracking walks.
Rescaling the weighted non-backtracking matrix by \(r\) gives
transition weights \(s_f r_f/r_e\) with row sums at most one.
Taking \(s_e=1/(\Delta-1)\) and \(r_e=1\) recovers \eqref{eq:tree}.
All universal bounds hold under \eqref{eq:nb}, with constants also
depending on \(s_-,s_+\) and \(A\). We need no positive lower bound on \(t_e\).

The proof of Theorem~\ref{thm:gain} uses the variance twice. For
uniform updates a bound on \(V\) limits the number of entropy levels
at which mixing is slow. For any scan, the variance is itself a
lower bound on the time, up to a constant. Together these give
\[
 \frac{\tu}{\topt}\lesssim
 \frac{nX\log(1+V/X^3)}{\max\{V,n\ell\}}.
\]
Optimizing in \(V\) gives the claimed dependence on the first zero.
To attain it we separate the roles of two parts of the graph.
A collection of strongly coupled regions sets the scale \(X\).
The remaining sites force the scan to spend order \(n\ell\) updates
even when their correlations are weak. For Theorem~\ref{thm:var}
we vary the number of regions while controlling both \(X\) and \(V\).

Section~\ref{sec:static} relates the first zero to self-avoiding paths
and the covariance matrix. Section~\ref{sec:times} derives the time
bounds from a sitewise entropy inequality. Section~\ref{sec:lower}
proves the lower bound for simultaneous mixing in many regions.
Sections~\ref{sec:extremal} and~\ref{sec:variance} give the constructions
for Theorems~\ref{thm:gain} and~\ref{thm:var}.
Sections~\ref{sec:entropy}--\ref{sec:paths} prove
Theorem~\ref{thm:entropy}. Section~\ref{sec:regions} adapts its
proof to pinned spins in \eqref{eq:marginal} to treat regional
variances. Section~\ref{sec:discussion} returns to local susceptibilities.

\subsection{Relation to earlier work}

\paragraph{Zero-free regions and susceptibility.}
Chen, Liu and Vigoda \cite{CLV} derive spectral independence from
multivariate stability. For the ferromagnetic Ising model, Kuchukova,
Pappik, Perkins and Yap \cite[Theorem~22]{KPPY} obtain influence bounds
from a univariate zero-free neighborhood uniform over pinnings.
Our bounds use the first zero of the unconditioned model, even
as it approaches the origin.

For general finite ferromagnets, the sharp lower bound on the first
zero due to Cao and Xiao \cite[Theorem~1.1]{CX} implies
\(X\lesssim\max_i\chi_i\). On simple graphs under \eqref{eq:tree}, one
can deduce the other direction by combining the sitewise representation
of magnetization in terms of zeros \cite[Lemma~12.9]{W} with
Pei's real-field estimate \cite[Proposition~2.2]{Pei}. Indeed, at field
\(h=\theta\) these give
\(\theta\chi_i\lesssim\mathbb E_{\theta}\sigma_i\lesssim\theta^{1/3}\).
Bencs et al.~\cite{Bencs} use the self-intersection time of a
non-backtracking walk to bound the mixing time on regular graphs at
the tree threshold. Under \eqref{eq:nb}, our path estimates compare
the largest row sum, the norm and the total mass of the path matrix
with those of \(C\) on each graph.

The conjecture that finite covers cannot delay the first zero is
known for two-sheeted covers with lifted couplings \cite{W}.
Appendix~\ref{app:cover} relates these covers to scan performance.
For the log of their mean partition function, the Hessian in the
site fields at zero has norm comparable to \(\kappa\) and entry sum
comparable to \(V\). These two quantities determine
\(L(\one/n)/L(p^\chi)=n\kappa/V\) up to constants.

\paragraph{Critical mixing.}
Below the tree threshold, Mossel and Sly \cite{MS} proved rapid
mixing under a strict degree-dependent bound on the couplings.
At equality, Chen, Chen, Yin and Zhang \cite{CCYZ} and Prodromidis
and Sly \cite{PS} proved polynomial mixing bounds. Chen, Shao and
Shi \cite[Theorem~A]{OM} determine the worst-case order \(n^{3/2}\)
for the zero-field ferromagnet with uniform critical coupling on
simple graphs of bounded degree. Theorem~\ref{thm:uniform} identifies
the graph sequences attaining this order. The estimate
\(\tu\lesssim nX\log(2+n/X^2)\) obtained by using \(V\lesssim nX\)
in our bound would lose a factor of order \(\ell\) at
\(X=(n\ell)^{1/3}\) when divided by the lower bound \(c n\ell\).
Keeping \(V\) in both estimates yields the sharp speedup.

The proof of \cite[Theorem~B]{OM} controls the entropy remaining
under partial observations. In particular, observations off a path
compensate for the extra factor at its root. We use this idea with
independent reveals at site-dependent probabilities. We smooth the
rates along non-backtracking walks and transfer a path contribution
to a record with one more spin revealed. This yields the sitewise
minimum in Theorem~\ref{thm:entropy} for arbitrarily unequal scan
probabilities.
Bauerschmidt and Dagallier
\cite{BD} and Chen and Eldan \cite{CE} bound functional inequalities
using susceptibility or covariance integrated along a path of
temperatures. In Theorem~\ref{thm:scan}, \(L(p)\) uses the covariance
at the target temperature alone.

The restriction to single-site heat bath matters for the interpretation
of these results. For simple graphs at uniform critical coupling, Miao
\cite[Theorem~1.1]{Miao} gives an approximate sampler with near-linear
expected work using the even-subgraph representation.

\paragraph{Choosing the update frequencies.}
Roch \cite{Roch} studies the same choice of scan distribution for the
relaxation time. He bounds the gain by \(n\) and uses canonical paths
to choose rates on low-temperature Ising trees.
Chimisov, \L atuszy\'nski and Roberts \cite{CLR} optimize a covariance
criterion exact for the Gaussian spectral gap. Mitliagkas and Mackey
\cite{MM} use Dobrushin influences to design scan sequences.
Theorem~\ref{thm:scan} compares \(L(p)\) with the relaxation time for
every \(p\). Theorems~\ref{thm:gain} and~\ref{thm:var} optimize the
total variation mixing time.

For the bounded-degree spin systems studied by Hayes and Sinclair
\cite{HS}, their \(n\log n\) lower bound extends to
\(\max_i p_i=O(1/n)\). They also give a constrained model that mixes
in linear time for suitable rates. For zero-field Ising ferromagnets
on arbitrary graphs with uniform updates, Ding and Peres
\cite[arXiv version, Appendix]{DP} prove a lower bound of
\(\tfrac12 n\log n-3n\log\log n\).
We use their coupling with a weighted test to obtain the leading
constant \(1/2\) as a lower bound for every fixed scan distribution.
Our comparison for update sequences chosen in advance uses products
of projections, as in the scan comparisons of Kwon~\cite{Kwon}.

\paragraph{Independent components and connected graphs.}
For a continuous-time product of \(k\) reversible chains with rates
\(r_j\) and unit-rate relaxation times at least \(v\), the product
bound of Chen and Kumagai \cite{CK} and an eigenfunction test give
\(\sum_j\exp(-2r_jt/v)=O(1)\) at mixing. Thus for total rate \(r\)
one needs \(t\gtrsim kv\log(2k)/r\).
In our construction (Section~\ref{sec:extremal}, \eqref{eq:allocation}),
the regions interact across edges of fixed positive weight. We select weakly correlated boundaries and compare
the projected chain to independent regions in small negative fields.

Nonisomorphic graphs can have identical bivariate Ising polynomials
\cite{Vinci}, hence equal partition functions for all uniform fields
and couplings. Theorem~\ref{thm:var} fixes the underlying graph,
matches two statistics exactly and quantifies the remaining variation
in the optimal mixing time.

\section{From the first zero to the covariance matrix}\label{sec:static}

Write \(\tail(e),\headv(e),\bar e\) for the tail, head and reversal of
a directed edge. Enlarge \(A\) in \eqref{eq:nb} so that
\(\sum_{\tail(e)=i}s_e r_e\le A\) for every vertex.
The same bounds hold on every subgraph. We use the following comparison
throughout. Under any real fields and any pinning, the covariance of
two spins is between zero and \(C_{ij}\). The lower bound follows
from monotonicity in each field, and the upper one from Ding, Song and Sun
\cite[arXiv version, Corollary~1.3]{DSS}, taking limits for pins. Here one can merge
parallel edges by adding their couplings. Monotonicity follows by
using the same site choices and uniforms in two heat baths with
ordered fields. The conditional plus probabilities are increasing
in both fields and neighboring spins, so order is preserved also
in a stationary coupling. At zero field, even after
arbitrary pinnings, both probabilities of an unpinned spin are at
least a constant \(\delta>0\), by conditioning on all its neighbors.

For a vertex-simple path \(\gamma\) put \(w(\gamma)=\prod_{e\in\gamma}t_e\).
Let \(S_l(i,j)\) be the total weight of paths of length \(l\) from
\(i\) to \(j\), with \(S_0=I\). Set
\[
  S=\sum_{l\ge0}S_l,\quad R_i=(S\one)_i,\quad R=\max_i R_i,
  \qquad s=\|S\|_{2\to2}.
\]
We distinguish entrywise inequalities from positive semidefinite order
\(\preceq\). Our goal is the following comparison.
\begin{proposition}\label{prop:static}
Under \eqref{eq:nb},
\begin{align}
 R&\asymp \max_i\chi_i\asymp X,\qquad
 \one^\top S\one\asymp V,\qquad s\asymp\kappa, \label{eq:static}\\
 X/\log(2+B)&\lesssim \kappa\lesssim X,\qquad
 n\le V\lesssim n^{3/2},\qquad X^3\le V. \label{eq:kappa}
\end{align}
\end{proposition}

\subsection{An estimate for the loss on a path}

For a graph \(H\), let \(W(H)\) be the sum of products of the \(t_e\)
over edge sets of even degree at every vertex. Put
\[
 D(\gamma)=\log\frac{W(G)}{W(G-V(\gamma))}.
\]
Expanding each edge factor as
\(\cosh J_e(1+t_e\sigma_i\sigma_j)\) and summing over spins gives
\begin{equation}\label{eq:sandwich}
 \sum_{\gamma:i\to j}w(\gamma)e^{-D(\gamma)}
          \le C_{ij}\le S(i,j).
\end{equation}
For distinct endpoints the numerator of the correlation sums over
edge sets with exactly two odd vertices. Removing one simple path
leaves an even set. Conversely, adjoining an even set disjoint from
the vertices of the path makes the path recoverable as a component.
The diagonal case follows from \(C_{ii}=1\).

\begin{lemma}\label{lem:loss}
For each \(i,l\),
\[
 \sum_{|\gamma|=l,\,\gamma(0)=i} w(\gamma)\le A,\qquad
 \sum_{|\gamma|=l,\,\gamma(0)=i} w(\gamma)D(\gamma)\le A^2/2.
\]
\end{lemma}
\begin{proof}
Start a walk at \(i\) with first-step probabilities \(t_f r_f/A\),
then use \(t_f r_f/r_e\) for \(e\nb f\). Stop on missing mass or at
the first repeated vertex. The probability of a given nonempty
simple prefix ending in \(e\) is \(w(\gamma)r_e/A\).
This proves the first inequality.

On survival to step \(j\), let \(v_j\) be the current vertex,
\(G_j=G-\{v_0,\ldots,v_{j-1}\}\), and let \(U_j\) be the sum of
weights of unoriented simple cycles through \(v_j\) in \(G_j\).
Then
\[
 \log\frac{W(G_j)}{W(G_j-v_j)}\le
 \sum_{B\ni v_j}\log(1+w(B))\le U_j.
\]
Indeed one can remove edge-disjoint simple cycles through \(v_j\)
from an even set until no edge there remains. The collection of
removed cycles and the remainder determine the original set.
Each cycle can be followed in either direction with conditional
probability at least \(w(B)/A\) per direction, including cycles of
length two. The previous vertex is absent from \(G_j\). These events
are disjoint even across different \(j\), since \(j\) is the first
visit time of the first vertex revisited. With \(U_j=0\) after death
we get \(\E_i\sum_j U_j\le A/2\). On a surviving prefix the loss
telescopes and is bounded by \(\sum_{j=0}^l U_j\). The prefix
probability proves the second inequality, also for \(l=0\).
\end{proof}

Let \(L\) be the first length at which the largest survival probability
over starting vertices is at most \(1/(2A)\). After any nonempty prefix,
the probability of surviving \(L\) more steps is at most \(A\) times
the fresh probability, by comparing the first step. Summing over
successive intervals of length \(L\) gives \(R\le 2AL\).
At a vertex maximizing survival to \(L-1\), the path mass \(b_l\)
at each length \(l<L\) exceeds \(1/(2A)\). By Jensen's inequality
its contribution to the left of \eqref{eq:sandwich}, summed over
endpoints, is at least \(b_l\exp(-A^2/(2b_l))\gtrsim1\).
Thus \(\max_i\chi_i\asymp R\).

For the operator norm choose a nonnegative unit vector \(u\) with
\(Su=su\). Splitting a path in two gives
\(\sum_l(l+1)S_l\le S^2\) entrywise. Hence paths with \(l+1\le 2s\)
have total mass \(b\ge s/2\) under the weights \(u_i w(\gamma)u_j\).
For each length the symmetric matrix of weighted losses has norm at
most \(A^2/2\), by Lemma~\ref{lem:loss}. Jensen's inequality now gives
\[
 \kappa\ge u^\top C u\ge b\exp(-sA^2/b)\gtrsim s.
\]
The reverse bound follows from \eqref{eq:sandwich}.

Finally let \(a_l,z_l\) be the total path masses at length \(l\)
without and with the factor \(e^{-D}\), respectively. Split a path
of length \(2k+j\), \(j=0,1\), after \(k+j\) edges. For the last
\(k\) edges alone compute the loss in the original graph. If it is
at most \(D_0\), sum over the first part in reverse. Otherwise
fix the first part and use Lemma~\ref{lem:loss} on the suffix. Thus
\[
 a_{2k+j}\le A e^{D_0} z_k+\frac{A^2}{2D_0}a_{k+j}.
\]
Summing with \(D_0=2A^2\) absorbs at most half the total mass,
so \(\one^\top S\one\lesssim\sum_l z_l\le V\).

\subsection{The field recursion}\label{sec:field}

Allow site fields \(h_i\). Half the log odds at the root \(i\)
can be computed on a finite tree of simple paths by the recursion
\begin{equation}\label{eq:field}
 U_v=h_v+\xi_v+\sum_{w\text{ child of }v}f_{t_{vw}}(U_w),
 \qquad f_t(z)=\tfrac12\log\frac{\cosh(z+J)}{\cosh(z-J)}
              =\atanh(t\tanh z).
\end{equation}
Here \(J=\atanh t\), and a tree vertex carries the field of its
last graph vertex.
To see this, delete the root. The ratio of the two remaining partition
functions changes the field shifts at its neighbors from \(-J_e\)
to \(J_e\), one incident edge at a time in a fixed order.
For one such change, half the log ratio is \(f_{t_e}\) of the
neighbor's half log odds with that shift omitted. All other shifts
are held fixed. Iterate on the smaller graph, collecting the real
shifts in \(\xi_v\). This also handles parallel edges and fixed spins.
The root magnetization is \(\tanh U_i\). Descendant paths in any
subtree have total weight at most \(R\), including the empty path.

For \(|\Im z|\le1/4\), taking the analytic branch from the real axis,
\[
 |f_t'(z)|=\frac{t}{|1+(1-t^2)\sinh^2z|}\le t\sec^2(\Im z).
\]
Consequently \(|\Im f_t(z)|\le t(|\Im z|+C_0|\Im z|^3)\).
For uniform field \(\ii a\), \(0\le a\le c R^{-3/2}\), induction
from the leaves gives \(|\Im U_v|\le2aR\). Indeed, assuming this for
strict descendants and expanding the linear terms all the way down
gives the bound \(aR+C_0(2aR)^3R\le2aR\). Choose \(c\) small enough
also to keep the arguments in the strip. All root magnetizations
therefore continue analytically along this segment. Their sum \(Z'/Z\)
would have a pole at each zero, so \(X\lesssim R\).

On the real axis \(f'_t\) is even and decreases away from zero. There
is a constant \(c>0\) such that
\begin{equation}\label{eq:cubic}
 f_t(u)\le tu(1-cu^2)\quad(0\le u\le1).
\end{equation}
This follows by integrating the derivative and using \(t\le s_+<1\).
For uniform fields \(h,-h\), \(h>0\), the half difference
\(d_v=(U_v(h)-U_v(-h))/2\) obeys
\(0\le d_v\le h+\sum_w f_{t_{vw}}(d_w)\), by centering each interval
of integration. With \(a=(h/c)^{1/3}\) and \(Aa\le1\), induction at a
vertex reached along \(e\) gives
\[
 d_v\le h+a(1-ca^2)\sum_{e\nb f}s_f r_f\le a r_e .
\]
At the root, spin symmetry gives \(U_i(h)=d_i\le h+Aa\).
Using the trivial bound for larger \(h\), we have
\(m_i(h)=\E_h\sigma_i\lesssim h^{1/3}\).

We recall the sitewise representation from \cite[Lemma~12.9]{W}.
Write \(F_i(z)=m_i(h)\) for \(z=e^{-2h}\). This rational function
has positive real part in the unit disk. Indeed write the multivariate polynomial with the
other variables set to \(z\) as \(P_++z_iP_-\).
The multivariate Lee--Yang theorem gives \(P_+\ne0\) and
\(|P_-/P_+|\le1\), and \(F_i=(P_+-zP_-)/(P_++zP_-)\).
Spin reversal and real coefficients give zero real part on the
circle off the roots. Thus its real part is the Poisson integral
of a probability measure supported on the roots. To see this directly,
take a weak limit of the densities \(\Re F_i(r e^{\ii u})\,du/(2\pi)\)
as \(r\uparrow1\). Their mass is \(F_i(0)=1\), and they vanish uniformly on closed arcs away from
the roots. Poisson's formula on the smaller disks gives the assertion.
On the real field axis this says, for weights \(\beta_{ij}\ge0\)
summing to one,
\[
 m_i(h)=\sum_j\beta_{ij}
 \frac{\sinh h\cosh h}{\sinh^2 h+\sin^2s_j},\qquad
 \chi_i=\sum_j\frac{\beta_{ij}}{\sin^2s_j}.
\]
At \(h=\theta\) it follows that
\(\theta\chi_i\lesssim m_i(\theta)\lesssim\theta^{1/3}\).
Together with the path comparisons this proves \eqref{eq:static}.

We record a further consequence of the real recursion.
\begin{lemma}\label{lem:distance}
If two boundary conditions differ only at distance at least \(l\ge1\)
from a vertex, the difference of its magnetizations is \(O(l^{-1/2})\),
uniformly in the remaining real fields and common pins.
\end{lemma}
\begin{proof}
Use the same deletion orders up to the differing boundary.
One step above it, half differences of log odds are bounded by
\(\Delta\atanh s_+\). If at one level they are bounded by \(a r_e\)
on incoming edges, at the preceding nonroot level the same bound
holds with \(a\) replaced by \(a(1-c'a^2)\). Indeed on a fixed bounded
interval \eqref{eq:cubic} holds with a smaller positive constant,
by the derivative formula. Choose it so the factor is positive.
Each iteration increases \(a^{-2}\) by at least \(2c'\).
The last step to the root costs only a constant factor.
\end{proof}

\subsection{Long paths and the operator norm}

Equation~\eqref{eq:zeros} gives \(V\ge\max\{n,X^3\}\) and
\(B\asymp V/X^3\). Since \(V\le nR\lesssim nX\), we have
\(X\lesssim\sqrt n\) and \(V\lesssim n^{3/2}\).
Put \(D=\{i:R_i\ge R/(2A)\}\). Starting at a maximizer of \(R_i\),
prefixes ending at the first exit from \(D\) have total weight at
most \(A\), across all lengths, by the walk of Lemma~\ref{lem:loss}.
The remaining weight from any exit point is at most \(R/(2A)\).
Thus the maximum row sum on \(G[D]\) is at least \(R/2\).
Apply \eqref{eq:static} to that induced graph with free boundary.
Its own variance satisfies
\[
 |D|R\ge V_D\ge X_D^3\gtrsim R^3.
\]
In particular \(|D|\gtrsim R^2\). For \(m=\lfloor R/(4A^2)\rfloor\)
and \(U=\sum_{l\ge m} S_l\), we have
\((U\one)_i\ge R/(4A)\) on \(D\), so \(\|U\one\|_2^2\gtrsim R^4\).

Set \(k=\lfloor m/(2s)\rfloor\). Splitting each path into \(k+1\)
pieces, allowing empty pieces, gives entrywise
\[
 (2s)^k U\le\sum_l \binom{l+k}{k}S_l\le S^{k+1}.
\]
For \(k>0\) and \(l\ge m\) the binomial coefficient is at least
\((m/k)^k\). Acting on \(\one\) now gives
\[
 R^4\lesssim 4^{-k}\|S\one\|_2^2
       \le 4^{-k} R\one^\top S\one\lesssim4^{-k}RV .
\]
Hence \(4^k\lesssim B\), which proves \eqref{eq:kappa} and completes
the proof of Proposition~\ref{prop:static}.

\section{Time bounds for a fixed model}\label{sec:times}

Let \(P_i\) be the heat-bath update at \(i\), an orthogonal projection
on \(L^2(\mu)\). Write \(P=\sum_i p_i P_i\). For a law \(\nu\) define
\[
 \HH(\nu)=D(\nu\Vert\mu),\qquad A_i(\nu)=\HH(\nu)-\HH(\nu P_i).
\]
Here \(D\) is relative entropy, with \(0\log0=0\).
By the chain rule, \(A_i\) is the mean under \(\nu\) of the relative
entropy of the conditional spin law at \(i\) given all other spins,
relative to the corresponding conditional law under \(\mu\).
We use the following inequality, proved in
Sections~\ref{sec:entropy}--\ref{sec:paths}.

\begin{theorem}[Sitewise entropy bound]\label{thm:entropy}
Under \eqref{eq:nb}, for every diagonal matrix \(D_w=\diag(w_i)\succeq C\)
and every law \(\nu\),
\begin{equation}\label{eq:local}
 \HH(\nu)\lesssim\sum_i\min\{w_i A_i(\nu), A_i(\nu)^{2/3}\}.
\end{equation}
The constant is independent of \(w\) and \(\nu\).
\end{theorem}

Convexity gives \(\HH(\nu)-\HH(\nu P)\ge\sum_i p_i A_i(\nu)\).
The initial entropy is \(O(n)\) since each configuration has mass
at least \(\delta^n\). Entropy at most \(1/8\) suffices by Pinsker's
inequality. We will often sum the numbers of steps spent at levels
\(h<\HH\le2h\), \(h=2^j/8\), \(j\ge0\). If the decrease per step
there is at least \(b(h)\), the cost is at most \(1+h/b(h)\).

\subsection{Two lower bounds}

One lower bound allows us to draw the entire update sequence in advance,
independently of the initial state and heat-bath randomness. The word
may have random length and the output law is averaged over the word.
Let \(\tpre\) be the minimum expected cost, interpreted as an infimum,
at worst-case distance at most \(1/4\).

\begin{lemma}\label{lem:word}
If such a word has expected counts \(a_i\) and meets the mixing
requirement, then
\[
 \diag(a_i)\succeq (1-1/\sqrt2)^2 C.
\]
In particular \(\tpre\gtrsim V\) and \(T(p)\gtrsim L(p)\).
\end{lemma}
\begin{proof}
Let \(K\) be the average of the word kernels \(K_w\). Any two rows
of \(K\) have total variation distance at most \(1/2\).
The same holds for \(K^*K\), since the adjoint is a Markov kernel.
Hence \(K^*K\) contracts oscillation by a factor at most \(1/2\).
Applying this to its eigenfunctions shows
\(\|Kf\|_2\le\|f\|_2/\sqrt2\) for centered \(f\).
For a fixed word let \(g_0=f\), \(g_j=P_{i_j}g_{j-1}\) in the order
of application to functions, ending at \(K_w f\).
The projection identity used in \cite{Kwon} gives
\begin{align*}
 \ip{f}{f-K_w f}
 &=\sum_j\ip{(I-P_{i_j})f}{(I-P_{i_j})g_{j-1}}\\
 &\le\left(\sum_j\|(I-P_{i_j})f\|_2^2\right)^{1/2}
       \left(\|f\|_2^2-\|K_w f\|_2^2\right)^{1/2}.
\end{align*}
Bound the second factor by \(\|f\|_2\), average and use Jensen's
inequality. For \(f=u^\top\sigma\), the left side after averaging
is at least \((1-1/\sqrt2)u^\top C u\), and
\(\|(I-P_i)f\|_2^2=u_i^2\E_\mu\Var_\mu(\sigma_i\mid\sigma_{-i})\le u_i^2\).
This proves the matrix inequality. Test on \(\one\) or take \(a_i=T(p)p_i\).
\end{proof}

\begin{lemma}\label{lem:unvisited}
If the chain from all plus is within \(1/4\) of equilibrium at time \(t\),
then for \(u_i=(1-p_i)^t\),
\begin{equation}\label{eq:unvisited}
 a^\top u\le4\sqrt{a^\top C a}\quad(a\ge0),\qquad
 t\ge\tfrac n2(\log n-\log\log n)-O(n)\quad(n\ge3).
\end{equation}
\end{lemma}
\begin{proof}
Use the monotone coupling of \cite[arXiv version, Appendix]{DP} with a stationary
chain. Given the sequence of sites, its final configuration \(\sigma\)
has law \(\mu\). Let \(I\) be the unvisited set. The weighted spin
sum in the chain from all plus dominates
\[
 Y=\sum_{i\in I}a_i+\sum_{i\notin I}a_i\sigma_i .
\]
The first term has mean \(m=a^\top u\) and variance at most \(\sum_i a_i^2\)
since the unvisited indicators have pairwise nonpositive covariances.
The second has conditional mean zero and conditional variance at most
\(v=a^\top C a\) by entrywise positivity. Thus \(\Var Y\le2v\).
For \(m>0\), testing above \(m/2\) gives a difference of probabilities
at least \(1-12v/m^2\), proving the first bound.

For \(V\le n\log n\), convexity gives
\(n(1-1/n)^t\le\one^\top u\le4\sqrt{n\log n}\), as needed.
Otherwise let \(\lambda\) be the largest eigenvalue with nonzero
component in \(M\). The Dirichlet form of \(M\) is at most one, so
\(1>\lambda\ge1-1/V>0\). Since \(P\) is positive semidefinite,
\(f=\lim_{j\to\infty}\lambda^{-j}P^j M\) is a nonzero eigenfunction.
It is odd and increasing, hence \(f(+)=\|f\|_\infty\).
The distance from all plus is at least \(\lambda^t/2\), giving
\(t\ge(V-1)\log2\).
\end{proof}

\subsection{Proofs of Theorems \ref{thm:uniform} and \ref{thm:scan}}

We begin with arbitrary frequencies. For \(D_w=L(p)D_p\) the linear part of \eqref{eq:local} gives
\(\HH\lesssim L(p)\sum_i p_i A_i\), hence \(T(p)\lesssim L(p)\ell\).
Apply the same inequality to the density \(1+\epsilon f\) for any
centered \(f\). Dividing by \(\epsilon^2/2\) and taking the limit
gives \(\Var_\mu f\lesssim L(p)\ip{f}{(I-P)f}\).
Testing the gap with linear functions as in Lemma~\ref{lem:word}
gives \(\trel(p)\ge L(p)\).

Testing \(L(p)\) on \(\one\) gives \(L(p)\ge V\).
The quadratic form of \(D_\chi-C\) is
\(\tfrac12\sum_{ij}C_{ij}(f_i-f_j)^2\ge0\), so \(L(p^\chi)=V\).
If \(L(p)=V\), the positive semidefinite matrix \(VD_p-C\) has zero
quadratic form on \(\one\), hence annihilates it. This forces
\(p=p^\chi\). The two lemmas prove the remaining lower bounds in
Theorem~\ref{thm:scan}.

For uniform updates put \(D_0=\sum_i A_i\). With \(w_i=\chi_i\),
interpolation at each site followed by H\"older's inequality gives
\[
 \HH\lesssim\sum_i (\chi_i A_i)^{1/4}(A_i^{2/3})^{3/4}
       \le V^{1/4}D_0^{3/4}.
\]
Taking \(D_w=\kappa I\) also gives \(\HH\lesssim\kappa D_0\).
At level \(h\), the cost is therefore at most
\(O(1+n\min\{\kappa,(V/h)^{1/3}\})\).
Above \(h_*=\max\{1,V/\kappa^3\}\) the geometric sum costs \(O(n\kappa)\).
At and below it use the linear bound. This yields
\[
 \tu\lesssim n\kappa\log(2+V/\kappa^3)
       \lesssim nX\log(2+B)\lesssim nV^{1/3}.
\]
For the middle inequality use \(\kappa\lesssim X\),
\(B\asymp V/X^3\) and \(\kappa\log^+(X/\kappa)\le X/e\), where
\(\log^+a=\max\{0,\log a\}\). The lower bound follows from
\(L(\one/n)=n\kappa\) and Proposition~\ref{prop:static}.
Finally \(X^3\le V\lesssim nX\) and \(V\lesssim \tu\lesssim nV^{1/3}\)
give all equivalences in Theorem~\ref{thm:uniform}.

\paragraph{Unequal costs.}
If an update at \(i\) costs \(c_i>0\), put \(x_i=\sqrt{c_i}\).
Excluding the cost of choosing the scan, Lemma~\ref{lem:word}
gives a lower bound of order \(x^\top C x\) for the expected cost
of any sequence chosen in advance that meets the mixing requirement.
With \(w_i=(Cx)_i/x_i\),
\[
 f^\top(D_w-C)f=\tfrac12\sum_{i,j} C_{ij}x_i x_j
                       (f_i/x_i-f_j/x_j)^2\ge0.
\]
The scan \(p_i=w_i/\sum_j w_j\) has \(L(p)\le\sum_j w_j\)
and mean step cost \(x^\top Cx/\sum_j w_j\).
Thus Theorem~\ref{thm:scan} gives mixing at expected cost \(O(\ell\,x^\top Cx)\).
This comparison concerns single-site updates chosen independently
of the spins.

\subsection{Universal bounds in Theorems \ref{thm:gain} and \ref{thm:var}}\label{sec:universal}

Since \(V/X^3\ge1\), we have
\[
 \frac{\tu}{\topt}\lesssim
 \frac{nX\log(1+V/X^3)}{\max\{V,n\ell\}}.
\]
The right side increases up to \(V=n\ell\) and then decreases,
by concavity of the logarithm. This gives \eqref{eq:gain} even if
that variance cannot occur at the specified zero. If the gain has
maximal order, the restriction on \(X\) in the introduction forces
\(V\gtrsim n\ell\), and \(\tu/\topt\lesssim nV^{-2/3}\) forces
\(V\lesssim n\ell\).

For \(p_i=(1/n+\chi_i/V)/2\) put \(D=\sum_i p_i A_i\).
Using the two parts of \eqref{eq:local} separately gives
\[
 \HH\lesssim\min\left\{\sum_i\chi_i A_i,\ n^{1/3}D_0^{2/3}\right\}
       \lesssim \min\{VD,nD^{2/3}\}.
\]
At level \(h\) the cost is \(O(1+\min\{V,n^{3/2}/\sqrt h\})\).
The part above \(\max\{1,n^3/V^2\}\) costs \(O(V)\), and the remaining
levels cost \(O(V\log(2+n^3/V^2))\). This proves \eqref{eq:var}.

\begin{lemma}[A bounded number of groups]\label{lem:groups}
Partition the sites into a bounded number of nonempty groups. Suppose
\(C\preceq D_w\), with \(w_i=b_j\) on a group of size \(M_j\).
Give group \(j\) mass \(r_j>0\) and sample uniformly within it.
With a constant that may also depend on the number of groups,
\[
 T(p)\lesssim \sum_j\frac{M_j b_j}{r_j}
                     \log(2+M_j/b_j^2).
\]
\end{lemma}
\begin{proof}
Writing \(S_j=\sum_{i\text{ in }j} A_i\), a group contributes at most
\(\min\{b_j S_j,M_j^{1/3}S_j^{2/3}\}\) to \eqref{eq:local}.
At level \(h\) some group's contribution is at least a constant
times \(h\). The cost is at most
\[
 O\left(1+\max_j (M_j/r_j)\min\{b_j,\sqrt{M_j/h}\}\right).
\]
Bound the maximum by a sum and split the geometric series at
\(h=M_j/b_j^2\) in each group. Rounding costs \(O(\ell)\), absorbed
since \(b_j\ge1\).
\end{proof}

\section{A lower bound for simultaneous mixing}\label{sec:lower}

For disjoint nonempty sets \(R_j\) let \(E_j\) be the vertices of
\(R_j\) with a neighbor outside it. Write \(M_j=\sum_{i\in R_j}\sigma_i\),
\(v_j=\Var_\mu M_j\), \(W=\sum_j v_j\) and \(r_j=p(R_j)\).
The sets need not cover the graph.

\begin{proposition}\label{prop:lower}
Suppose \(|E_j|\le d_\partial\) for a fixed \(d_\partial\). Put \(T=T(p)\) and sort
\(d_j=Tr_j/v_j\) in nondecreasing order. Then
\begin{equation}\label{eq:order}
 d_{(q)}\gtrsim\log(2q),\qquad
 T\sum_j r_j\gtrsim\sum_j v_j\log(eW/v_j).
\end{equation}
The constants may depend on \(d_\partial\).
\end{proposition}

\begin{proof}
Lemma~\ref{lem:word} applied to \(\one_{R_j}\) gives \(d_j\gtrsim1\).
We can thus take \(q\) sufficiently large. We first select a subfamily
among the first \(q\) sets. The union \(E\) of their boundaries has
spin-sum variance \(O(q^{3/2})\). Indeed the real-field estimate of
Section~\ref{sec:field} and monotonicity give, for \(h>0\),
\[
 1+\tfrac12 h^2\Var_\mu M_E
 \le \E_\mu e^{hM_E}\le\exp(C_0|E|h^{4/3}),
 \qquad M_E=\sum_{x\in E}\sigma_x.
\]
For the upper bound integrate the mean in the field \(h\one_E\),
dominated at each site by the uniform-field mean. Use \(h=q^{-3/4}\).
Selecting \(m=\lfloor q^{1/8}\rfloor\) sets uniformly without replacement
and averaging shows that some set \(I\) of \(m\) indices satisfies
\begin{equation}\label{eq:weak}
 \sum_{\substack{j,l\in I\\j\ne l}}
   \sum_{x\in E_j,\,y\in E_l} C_{xy}
       \lesssim (m/q)^2 q^{3/2}\le q^{-1/4}.
\end{equation}

\paragraph{Comparison to a product.}
For \(F=\bigcup_{j\in I}R_j\) use subscripts on \(\mu\) to denote
marginals. Define
\[
 a_x=K\sum_{l\in I\setminus\{j\}}\sum_{y\in E_l}C_{xy}\quad(x\in E_j),
 \qquad
 \nu_j(d\sigma)\propto
 \exp\left(-\sum_{x\in E_j}a_x\sigma_x\right)\mu_{R_j}(d\sigma),
 \qquad \nu=\bigotimes_{j\in I}\nu_j .
\]
Take \(a_x=0\) in the interiors. For \(K\) sufficiently large the
conditional plus probability of each spin under \(\mu_F\) is at
least that under \(\nu\) for the same remaining configuration.
Indeed, given \(R_j\setminus\{x\}\), only the boundaries of the other
regions need to be revealed. Their interiors are then separated.
Revealing one spin \(y\) changes the conditional mean at \(x\) by
the conditional covariance divided, in absolute value, by twice the
probability of the revealed value. This is at most \(C_{xy}/(2\delta)\).
The half log odds are Lipschitz in the mean in this range. The total
change in half log odds is thus at most \(a_x\) in either direction,
while the tilt decreases them by \(a_x\). Interior odds are unchanged.
A flip at \(x\) consequently changes \(\log(d\mu_F/d\nu)\) by at
most \(4a_x\). Its oscillation is \(O(q^{-1/4})\) by \eqref{eq:weak},
so \(\|\mu_F-\nu\|_{\tv}=O(q^{-1/4})\).

Start the original chain from all plus. Its projection on \(F\)
stochastically dominates the chain from all plus for \(\nu\), using
the same sites and doing nothing outside \(F\).
Here are the details of the censoring argument \cite{PW,DP}.
For a fixed sequence, the density relative to \(\mu\) remains increasing
by reversibility and monotonicity of each site kernel. An extra update
decreases the expectation of every increasing function, by nonnegative
conditional covariance of that function and the density given the
other spins. Later kernels preserve the comparison. At an update of
\(x\in F\) we may therefore insert enough updates to resample
\(\{x\}\cup F^c\) conditionally in the limit. Repeated sweeps starting
with \(x\) converge since a full sweep has strictly positive entries.
Projection now gives exactly the heat bath for \(\mu_F\). The marginal
and tilted kernels are monotone by nonnegative conditional covariances,
so the conditional comparison above gives the claimed domination by
using common uniform random variables.

\paragraph{Detecting a remaining bias.}
Run a rate-one Poisson clock for time \(u=8T\). The original distance
is at most \(1/4\), since at \(2T\) discrete steps it is at most
\(2(1/4)^2\) by contraction between rows, and the probability of fewer
than \(2T\) updates is at most \(e^{-9T/4}<1/8\).
The comparison chain now has independent regions of rates \(r_j\).
Its law \(\eta_u\) has increasing density relative to \(\nu\).
The event \(\{d\eta_u/d\nu\ge1\}\) attains total variation and is
increasing. Hence
\[
 \|\eta_u-\nu\|_{\tv}\le 1/4+\|\mu_F-\nu\|_{\tv}\le1/3.
\]

For a single region put \(g_j=\max\{-1,\min\{1,M_j/(4\sqrt{v_j})\}\}\)
and \(f_j=(g_j-\E_{\nu_j}g_j)/2\).
Then \(f_j\) is increasing, \(|f_j|\le1\) and
\(\|f_j\|_{L^2(\nu_j)}^2\gtrsim1\). For the last assertion, integrate
the covariance bound of \cite{DSS} twice in the direction
\(\one_{R_j}\) to obtain \(\E_\mu e^{sM_j}\le e^{s^2 v_j/2}\).
The resulting Gaussian tail gives \(\E_\mu M_j^4\lesssim v_j^2\).
Cauchy--Schwarz and spin symmetry place a constant mass on each
side beyond \(\pm\sqrt{v_j/2}\). The tilt changes densities by factors
between \(e^{-O(q^{-1/4})}\) and \(e^{O(q^{-1/4})}\).

Write \(P^{(j)}\) for the heat bath of \(\nu_j\) with probabilities
\(p_x/r_j\). Its Dirichlet form on \(f_j\) is \(O(1/v_j)\) by the
single-flip bound. At unit rate, the distance \(b_j(s)\) from all
plus at time \(s\) satisfies
\[
 2b_j(s)\ge
 \ip{f_j}{e^{-s(I-P^{(j)})}f_j}_{\nu_j}
 \ge c\exp(-C_1s/v_j).
\]
The first inequality compares to the initial density \(1+f_j\)
by monotonicity, and the second is Jensen's inequality for the
spectral measure. For two laws at distance \(b\) the affinity
\(\sum_x\sqrt{\rho(x)\rho'(x)}\) lies between \(1-b\) and
\(\sqrt{1-b^2}\) by Cauchy--Schwarz. Multiplicativity of affinity
gives the product estimate of \cite{CK},
\[
 2/3\le 1-\|\eta_u-\nu\|_{\tv}
 \le \prod_{j\in I}(1-b_j(r_j u)^2)^{1/2}.
\]
Consequently \(m e^{-16C_1d_{(q)}}\lesssim1\), proving the order bound.

Choose \(b\) large enough that \(Z_0=\sum_j e^{-b d_j}=O(1)\).
Nonnegativity of relative entropy of \((v_j/W)_j\) with respect
to \((e^{-b d_j}/Z_0)_j\) gives
\[
 \sum_j v_j\log(W/v_j)\le bT\sum_j r_j+W\log Z_0.
\]
Since \(T\sum_j r_j\gtrsim W\), this proves \eqref{eq:order}.
\end{proof}

\section{Prescribing the first zero}\label{sec:extremal}

We now prove sharpness in Theorem~\ref{thm:gain}. All weights in
the constructions refer to \(t_e=\tanh J_e\). A cover of \(K_4\)
has four vertex classes, with a perfect matching between each pair.
We will join several covers by changing one matching.

\subsection{Pieces with large variance}

\begin{lemma}\label{lem:piece}
For each sufficiently large integer \(m\) there exists a connected
\(m\)-sheeted cover of \(K_4\) with spin-sum variance \(\asymp m^{3/2}\)
at weight \(1/2\). The same holds after removing an edge between
the first two classes.
\end{lemma}
\begin{proof}
Use six independent uniform matchings. From a uniform vertex run a
non-backtracking walk, choosing uniformly among the three first edges
and then among two. Expose partners only as needed. Before the first
revisit the next matching entry is fresh, since the only exposed
edge at the current vertex is the incoming one. The chance of a
revisit by \(l=\lfloor\sqrt m/8\rfloor\) is at most
\(\sum_{a<l}(a+1)/(m-a)<1/16\) for large \(m\).

Separately, relabel sheets along a spanning tree so that its matchings
are identities. The three remaining permutations are independent
and uniform. Disconnection requires a common invariant subset of
size at most \(m/2\), with probability at most
\(\sum_{a=1}^{\lfloor m/2\rfloor}\binom ma^{-2}=o(1)\).
Thus there is a connected sample with survival probability at least
\(1/2\) through length \(l\). At each positive length up to \(l\),
the total path weight is \(4m\cdot(3/2)\) times the survival probability.
Proposition~\ref{prop:static} gives the variance claim.

Every edge lies in a cycle, by lifting a triangle repeatedly until
it closes. Removing one edge preserves connectivity. Removing or
restoring a bounded number of edges changes the density by factors
bounded above and below by positive constants. All linear spin
statistics remain centered by symmetry, so their variances are
comparable before and after the change.
\end{proof}

Denote a piece with the edge removed by \(Y(m)\), with left and right
endpoints in the first and second classes. Let \(Y(1)\) be \(K_4\)
minus one edge, a diamond. Connect the right endpoint of each piece
to the left endpoint of the next, cyclically. This gives a connected
simple cubic cover. For any part \(H\), \(V(H),X(H),R(H)\) refer to
the graph in isolation, with its internal weights.

\begin{lemma}\label{lem:cross}
Let \(t_0=1/200\). On a chain or cycle of pieces with joining edges
of weight \(t_0\) and internal weights at most \(1/2\),
\[
 R(G)\le (1-3t_0)^{-1}\max_Y R(Y).
\]
If all edges have weight \(1/2\), the same bound holds with a
different absolute constant. A subgraph with all weights \(t_0\)
has \(R=O(1)\) and \(\theta>1\).
\end{lemma}
\begin{proof}
To reach a given endpoint for the first time, the path prefixes have
total weight at most \(3/2\). Indeed the non-backtracking walk with
transition probabilities \(1/3\) initially and \(1/2\) subsequently,
killed on missing mass or revisits, assigns each such prefix probability
at least \(2/3\) of its weight. Starting at the endpoint gives just
the empty path. With two exits the total weight of first crossings
is at most \(3t_0\). Iteration, ignoring previous pieces when bounding
the next segment, gives the geometric series.

At weight \(1/2\) the total first-exit weight is at most \(3/2\) by
the same walk, counting either exit in one event. On entering a new
piece the incoming edge cannot be reused. The prefix weights to
the opposite endpoint sum to at most one since the internal degree
at entry is two. Each subsequent crossing therefore costs a factor
at most \(1/2\). This argument also bounds paths crossing at least
\(j\ge1\) joins by \(3\cdot2^{1-j}\max_Y R(Y)\).

At weight \(t_0\) the positive lengths contribute at most
\(\sum_{l\ge1}3t_0(2t_0)^{l-1}\). For the zero, the recursion
\eqref{eq:field} is analytic for \(|\Im z|<\pi/2\).
Using \(|\cosh(u+\ii y)|\ge\cosh(u)\cos y\) in its derivative gives
\(|f_t'(z)|\le t\sec^2 y\) and \(|\Im f_t(z)|\le t\tan|y|\) there.
For uniform fields \(\ii a\) with \(0\le a\le1\) the imaginary parts
stay below \(\pi/3\) in absolute value, since
\(1+3t_0\tan(\pi/3)<\pi/3\). Thus \(Z'/Z\) has no pole on the segment.
\end{proof}

\subsection{Tuning one weight}

Fix \(n=4N\), \(1\le x\le c_0\sqrt n\). Take
\[
 m=\lceil b x^2\rceil,\qquad K=\lfloor N/(2m)\rfloor .
\]
Choose \(b\) large and then \(c_0\) small so that \(Y(m)\) is available
and \(m\le N/4\). In the cycle put \(K\) identical copies of \(Y(m)\)
in succession and then \(N-Km\) diamonds. The graph will stay fixed.
Choose \(1\le k\le K\). Let \(U\) be the union of the first \(k\)
pieces and \(F=U^c\). Set all edges internal to each of these \(k\)
pieces to a common \(t\in[t_0,1/2]\). Every other edge has weight \(t_0\).

At \(t=t_0\) we have \(X<1\). At \(t=1/2\), by Lemma~\ref{lem:piece},
\[
 X(G)\gtrsim R(G)\ge R(Y(m))\ge V(Y(m))/(4m)\gtrsim\sqrt m.
\]
Choose \(b\) so this exceeds \(x\). The polynomial \(P_G\) has continuous
coefficients, fixed degree and nonvanishing leading coefficient.
Its multiset of roots varies continuously, hence so does the shortest
angular distance \(2\theta\) from \(1\). There is a \(t\) giving
\(X=x\), even if a nearest root is multiple.

After this adjustment write \(Y=Y(m)\) with the chosen internal
weight. Lemma~\ref{lem:cross} and \(R(F)=O(1)\) give
\(x\lesssim R(G)\lesssim R(Y)+1\lesssim R(Y)\).
Consequently
\[
 x^3\lesssim X(Y)^3\le V(Y)\lesssim m^{3/2}\lesssim x^3.
\]
Removing the two joins of one piece shows that its variance in the
full law is also \(\asymp x^3\). Cutting instead the two edges from
\(U\) to \(F\) gives independent parts with covariance norms at most
\(R(U)\lesssim x\) and \(R(F)\lesssim1\). Comparing linear statistics
as in Lemma~\ref{lem:piece} yields
\begin{equation}\label{eq:two}
 C\preceq C_0\diag(x\one_U+\one_F),\qquad V\asymp n+kx^3.
\end{equation}
For the variance lower bound use nonnegative covariances and sum
the \(k\) regional variances and the \(|F|\ge n/2\) single-site variances.

\subsection{Optimal allocation and sharpness}

Let \(p_r\) choose \(U\) with probability \(r\), \(F\) otherwise,
and select uniformly inside the chosen set. For \(0<r<1\),
\begin{equation}\label{eq:allocation}
 \inf_{p:\,p(U)=r}T(p)\asymp T(p_r)\asymp
        \frac{kx^3\log(2k)}{r}+\frac{n\ell}{1-r}.
\end{equation}
For the lower bound apply Proposition~\ref{prop:lower} separately
to the \(k\) pieces and to the singletons of \(F\).
For the upper bound use Lemma~\ref{lem:groups} with \eqref{eq:two}
and \(|U|\asymp kx^2\). Taking \(r=|U|/n\) for the uniform scan
and \(r=1/2\) for the upper bound on the optimum gives
\begin{equation}\label{eq:onetune}
 \tu\asymp n\ell+nx\log(2k),\qquad
 \topt\asymp n\ell+kx^3\log(2k).
\end{equation}

Put \(d=n\ell/x^3\) and \(k_*=\max\{1,\lfloor\sqrt d\rfloor\}\).
Then \(k_*\le K\) for large \(n\) since
\(\sqrt d/(n/x^2)=\sqrt{x\ell/n}=o(1)\) uniformly.
We have \(\log(2k_*)\asymp\log(2+d)\) and
\(k_*\log(2k_*)\lesssim1+d\). Hence
\[
 \frac{\tu}{\topt}\gtrsim
 \frac{nx\log(2+d)}{n\ell+x^3}
 =\frac{x}{\ell}\frac{d}{1+d}\log(2+d)\asymp F_n(x).
\]
At \(k=K\), \(Kx^3\asymp nx\), so the gain is bounded.
In \eqref{eq:onetune} the two expressions on the right each change
by at most a factor four when \(k\) increases by one. Taking the first
crossing of any intermediate ratio therefore suffices, up to constants.
Table~\ref{tab:scans} compares \(k=1\) and \(k=K\) at \(x=(n\ell)^{1/3}\).

For general \(n\) take \(N=\lfloor n/4\rfloor\) and put the remaining
at most three isolated vertices in \(F\). Their first zero is
\(\ii\pi/2\). The construction still works after decreasing \(c_0\)
if necessary. For \((2/\pi)^{2/3}\le x<1\), \(F_n(x)=O(1)\), and for
\(x>c_0\sqrt n\), \(F_n(x)\le n/x^2=O(1)\).
Any model realizing such a value has gain at least one. This completes
the proof of Theorem~\ref{thm:gain}.

\subsection{Uniform couplings and two further comparisons}\label{sec:uniform-examples}

If we require only \(X\asymp x\), we can keep all weights equal to
\(1/2\) by using \(k\) large pieces and \(N-km\) diamonds, changing
the graph with \(k\). Lemmas~\ref{lem:piece} and~\ref{lem:cross}
give \(R(G)\asymp x\), \(R(F)=O(1)\), so
\eqref{eq:two}--\eqref{eq:onetune} still hold.
In particular take a single large piece occupying a fixed positive
fraction (at most half) of the vertices. Then \(\tu\asymp V\asymp n^{3/2}\).
In the middle half of the diamond chain every \(\chi_i\) is bounded.
Indeed the paths staying in the chain have bounded total weight,
and reaching the large piece costs \(2^{-\Omega(n)}\) times at most
\(O(\sqrt n)\) by the crossing estimate. On this set of order \(n\)
sites, \(p_i^\chi\lesssim1/V\). Using its indicator in
\eqref{eq:unvisited} gives \(n(1-C_1/V)^{T(p^\chi)}\lesssim\sqrt n\),
so \(T(p^\chi)\asymp V\ell\).

Taking \(k\) disjoint copies of a cover in Lemma~\ref{lem:piece}
gives \(X\asymp\sqrt m\), \(B\asymp k\). Proposition~\ref{prop:lower}
gives \(\topt\gtrsim k m^{3/2}\log(2k)\), matching the upper bound
on \(\tu\) in Theorem~\ref{thm:uniform}.

\begin{corollary}\label{cor:pre}
The largest gain \(\tu/\tpre\) has order \(n^{1/3}\) for maximum
degree three and weights at most \(1/2\).
\end{corollary}
\begin{proof}
In general \(\tu/\tpre\lesssim nV^{-2/3}\le n^{1/3}\).
Take a cover from Lemma~\ref{lem:piece} with \(m\asymp n^{2/3}\)
and fill the rest with isolated sites. Then \(V\asymp n\),
\(X\asymp n^{1/3}\) and \(B\asymp1\), so \(\tu\asymp n^{4/3}\).
Visit each isolate once and use the uniform scan on the cover
for its own mixing time \(O(m^{3/2})=O(n)\). The isolates are then
exactly stationary and independent of the cover.
\end{proof}

\section{Matching the zero and the variance simultaneously}\label{sec:variance}

We prove Theorem~\ref{thm:var}. Fix \(n=4N\) and
\(n^{1/3}\le x\le c_1\sqrt n\). We first build a graph supporting
several choices of the number of active pieces (Figure~\ref{fig:scales}).
Choose the constants in the order \(a,\lambda,b,k_0,\eta,c_1\). The first four
are sufficiently large, with \(k_0\) an integer, and the last two
sufficiently small.

\subsection{One graph for all the time scales}

Put
\[
 \mathcal K=\{k_0 2^j:j\ge0\text{ an integer},\
                          k_0 2^j\le\eta(n/x^2)^3\}.
\]
Use the large piece \(A_0=Y(\lceil ax^2\rceil)\) followed, in order
of increasing \(k\in\mathcal K\), by chains \(E_k\) of \(k\) identical
copies of \(Y(m_k)\), where \(m_k=\lceil b x^2 k^{-2/3}\rceil\).
Fill the remaining sheets with diamonds and close the cycle.
The pieces exist because
\(m_k\ge b\eta^{-2/3}x^6/n^2\ge b\eta^{-2/3}\).
In particular rounding changes the sizes by bounded factors. Summing
the geometric progression gives
\[
 \sum_{k\in\mathcal K} k m_k\lesssim b x^2(\max\mathcal K)^{1/3}
                     \le b\eta^{1/3}n .
\]
Choose \(\eta\) to make the total at most \(N/4\), then \(c_1\)
so small that \(\eta c_1^{-6}\ge2k_0\) and
\(\lceil ax^2\rceil\le N/4\). This ensures that \(\mathcal K\)
is nonempty and the diamonds occupy at least half the graph.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,draw=ink,font=\small]
  \foreach \y/\row in {0/1,-15/2} {
    \draw[ink,line width=.55pt,rounded corners=2.4mm]
      (0,\y) -- (125,\y) -- (125,\y-6.8) -- (0,\y-6.8) -- cycle;
    \filldraw[draw=ochre,fill=ochre!35,line width=.8pt] (8,\y) circle (3.8mm);
    \foreach \x in {25,35,45} {
      \ifnum\row=1
        \filldraw[draw=teal,fill=teal!60,line width=.85pt] (\x,\y) circle (3mm);
      \else
        \filldraw[fill=white,line width=.65pt] (\x,\y) circle (3mm);
      \fi
    }
    \foreach \x in {60,66,72,78,84,90} {
      \ifnum\row=2
        \filldraw[draw=teal,fill=teal!60,line width=.85pt] (\x,\y) circle (2.2mm);
      \else
        \filldraw[fill=white,line width=.65pt] (\x,\y) circle (2.2mm);
      \fi
    }
    \node[fill=white,inner sep=1pt] at (106,\y) {\(\cdots\)};
    \foreach \x in {5,10,...,55,70,75,...,120}
      \filldraw[fill=white] (\x,\y-5.7) -- ++(1.1,-1.1) -- ++(-1.1,-1.1)
                     -- ++(-1.1,1.1) -- cycle;
    \node[fill=white,inner sep=1pt] at (62.5,\y-6.8) {\(\cdots\)};
  }
  \foreach \x/\lab in {8/A_0,35/E_k,75/E_{2k}}{
    \node at (\x,7.5) {\(\lab\)};
  }
  \draw[ink!60] (21,4.6) -- (49,4.6) (57,4.6) -- (93,4.6);
\end{tikzpicture}
\caption{Two choices on the same cover in Theorem~\ref{thm:var}.
In each row the leftmost piece \(A_0\) has internal weight \(s\).
The dark circles have internal weight \(t\) and form \(E_k\) above
and \(E_{2k}\) below. All other edges have weight \(t_0\).
The counts are schematic. We choose \(s,t\) separately in each row.}
\label{fig:scales}
\end{figure}

\subsection{Solving the two equations}

For the chosen \(k\), write \(E=E_k\), \(F=(A_0\cup E)^c\).
Use weights \(s\) inside \(A_0\) and \(t\) inside each copy in \(E\),
with \((s,t)\in[t_0,1/2]^2\). All remaining edges, including the
joins, have weight \(t_0\). Removing at most four edges separates
\(A_0,E,F\), so uniformly on the rectangle,
\begin{equation}\label{eq:threevar}
 V\asymp V(A_0)+V(E)+V(F),\qquad V(F)\lesssim n .
\end{equation}
The comparison holds for any linear spin statistic by the density
argument of Lemma~\ref{lem:piece}, with constants independent of the
parameters of the construction. We arrange strict signs on opposite
sides of the rectangle as follows.

\begin{enumerate}
\item On \(s=1/2\), \(X\gtrsim R(A_0)\gtrsim\sqrt a\,x\). Fix \(a\)
so that \(X>x\) for every \(t\).
\item Throughout the rectangle \(V(A_0)\lesssim a^{3/2}x^3\).
At \(t=t_0\) we also have \(V(E)\lesssim n\). Since \(n\le x^3\),
choose \(\lambda>1\) so that \(V<\lambda x^3\) on that side and
the terms from \(A_0,F\) in the upper bound of \eqref{eq:threevar}
together are less than \(\lambda x^3/2\) everywhere.
\item At \(t=1/2\) the variance of each copy in \(E\) is
\(\gtrsim m_k^{3/2}\), by cutting its two joins separately for
each comparison. Nonnegative covariances imply
\(V\gtrsim k m_k^{3/2}\gtrsim b^{3/2}x^3\).
Choose \(b\) so that \(V>\lambda x^3\) for every \(s\).
\item At \(s=t_0\), Lemma~\ref{lem:cross} gives
\(X\lesssim 1+\sqrt b\,x k^{-1/3}\). Choose \(k_0\) large enough
that \(X<x\) for all \(t\) and all sufficiently large \(n\).
\end{enumerate}

For fixed \(s\), \(V\) is strictly increasing in \(t\).
For completeness, differentiating \(\E_\mu\sigma_i\sigma_j\)
in \(J_{uv}\) gives
\(\Cov_\mu(\sigma_i\sigma_j,\sigma_u\sigma_v)\ge0\).
To see the sign, take an independent copy \(\sigma'\) and set
\(p_i'=(\sigma_i+\sigma'_i)/2\), \(q_i'=(\sigma_i-\sigma'_i)/2\).
Twice the covariance is the expectation of the product of the two
differences, each of the form \(2(p_i'q_j'+q_i'p_j')\).
Expand the joint weight
\(\exp(2\sum J_{ij}(p_i'p_j'+q_i'q_j'))\).
All coefficients are nonnegative and each monomial has nonnegative
sum over the four choices \((\pm1,0),(0,\pm1)\) at each site.
The expansion converges absolutely. For the term \((i,j)=(u,v)\)
the covariance is strictly positive by full support. Summation
gives strict increase since some internal edge varies with \(t\).

There is therefore a unique \(t(s)\) in the interior with
\(V=\lambda x^3\). Compactness and uniqueness imply continuity.
As in Section~\ref{sec:extremal}, \(X(s,t(s))\) is continuous.
The endpoint signs give an interior solution with \(X=x\).
At this solution \(B\asymp\lambda\), so Theorem~\ref{thm:uniform}
gives \(\tu\asymp nx\).

\subsection{The optimal time after matching}

The choice of \(\lambda\) forces \(V(E)\gtrsim x^3\).
For a single copy \(Y\) in \(E\), Lemma~\ref{lem:cross} gives
\[
 x^3\lesssim V(E)\le |E|R(E)\lesssim k m_k R(Y).
\]
Thus \(R(Y)\gtrsim x k^{-1/3}\), whence
\(V(Y)\ge X(Y)^3\gtrsim x^3/k\). The upper bound
\(V(Y)\lesssim m_k^{3/2}\) has the same order.
Restoring the two joins of each copy preserves these bounds up to
constants. Proposition~\ref{prop:lower} on the \(k\) copies, together
with Lemma~\ref{lem:unvisited}, gives
\(\topt\gtrsim n\ell+x^3\log(2k)\).

The linear-statistic version of \eqref{eq:threevar} and the row
bounds in isolation imply
\[
 C\preceq C_0\diag\bigl(x\one_{A_0}+x k^{-1/3}\one_E+\one_F\bigr).
\]
Here \(R(A_0)\lesssim x\), \(R(E)\lesssim\sqrt{m_k}\) and \(R(F)\lesssim1\).
Give each of the three groups mass \(1/3\), uniformly inside it.
Their sizes are comparable to \(x^2,x^2 k^{1/3},n\), respectively.
Lemma~\ref{lem:groups} gives the matching upper bound
\[
                  \topt\asymp n\ell+x^3\log(2k).
\]
At \(k_0\) the logarithm is constant. At the largest \(k\) it is
comparable to \(\log(2+n^3/x^6)\). The increments are \(\log 2\).
Choosing the nearest available scale up to constants proves the
assertion for all \(z\).

Finally, for arbitrary \(n=4N+r\), \(0\le r<4\), put \(r\) isolated
sites into \(F\) \emph{before} solving the equations. All estimates
remain valid after decreasing \(\eta,c_1\) if needed.
For a prescribed variance \(v\) between \(\lambda n\) and
\(\lambda c_1^3 n^{3/2}\), use \(x=(v/\lambda)^{1/3}\).
The smallest and largest \(k\) realize the two bounds in
\eqref{eq:var}, since \(v\gtrsim n\) and
\(v\log(2+n^3/v^2)\gtrsim n\ell\) on this interval
(split at \(v=n^{5/4}\)). For \(v<\lambda n\) the bounds are both
of order \(n\ell\). For \(v>\lambda c_1^3 n^{3/2}\) both are of
order \(v\). In these outer ranges any model attaining \(v\)
suffices. This completes the proof of Theorem~\ref{thm:var}.

\section{A sitewise entropy inequality}\label{sec:entropy}

To prove Theorem~\ref{thm:entropy} we smooth \(1/w_i\) to set the
initial observation probabilities \(q_i\). For the linear term in
\eqref{eq:local}, raising \(q_i\) to a fixed level must take \(O(1/q_i)\)
time. Growth at rate \(bq_i\) in logarithmic time would cost order
\(q_i^{-1/b}\) for fixed \(0<b<1\). The relative loss \(O(q_i^\eta)\)
in Proposition~\ref{prop:speed} is integrable against \(dq_i/q_i\),
preserving the exponent.

Section~\ref{sec:observation} bounds covariance rows by simple paths
and transfers each selected path \(\gamma\) to a record with its endpoint
revealed. The required mass can exceed the direct hit probability by
a factor \(J(\gamma)>1\). Section~\ref{sec:paths} supplies the difference
by stopping some walks that turn away just before the hit
(Figure~\ref{fig:turn}). Before each turn the leading derivative
factors telescope, bounding the weight of continuing paths by their
survival factor \(Q_S(\gamma)\) and preventing double counting.

\subsection{Weighted walks}

For the non-backtracking walk we use the directed-edge quantities
\[
 x_e=s_e r_e,\qquad b_i=\sum_{\tail(e)=i}x_e,\qquad
 \mathsf{N}_{ef}=\one_{\{e\nb f\}}x_f/r_e,\qquad
 d_e=1-\sum_f \mathsf{N}_{ef},\qquad \pi_e=s_e r_e r_{\bar e}.
\]
Here \(\mathsf{N}\) is a substochastic matrix on directed edges. Set \(b_i=1\)
at isolates. The positive \(b_i,\pi_e\) and allowed transition
probabilities are bounded above and away from zero. The identity
\(\pi_e\mathsf{N}_{ef}=\pi_{\bar f}\mathsf{N}_{\bar f\bar e}\) gives
\(\sum_e\pi_e\mathsf{N}_{ef}=\pi_f(1-d_{\bar f})\).
Let \(W_l(i,j)\) sum the products of \(s_e\) over non-backtracking
walks of length \(l\) from \(i\) to \(j\), allowing revisits.
Then \(W_0=I\), each \(W_l\) is symmetric, and its row sums are at
most \(A\) by starting with probabilities \(x_e/b_i\) and continuing
according to \(\mathsf{N}\).

\begin{lemma}[Smoothing]\label{lem:smooth}
Let \(u_i>0\), \(C\preceq D_{1/u}\) and \(0\le g_i\le1\).
There exist \(v=v^0+v^1\) and a fixed \(K\ge2\) such that
\begin{align}
 v^0&\ge u,\quad C\preceq K D_{1/v^0},\qquad
 v^1\ge g,\quad \|v^1\|_2\le K\|g\|_2,\quad v_i\le K,\label{eq:v0}\\
 W_l v&\le K(l+1)^5v,\quad K^{-1}\le v_i/v_j\le K\quad(i\sim j),
 \qquad d_e+d_{\bar e}+s_e-t_e\le K v_{\tail(e)}.\label{eq:smooth}
\end{align}
\end{lemma}

\begin{proof}
Take \(f\ge0\), \(m=Cf\), \(\mathcal E=f^\top C f\).
For \(e=(i,j)\) set
\[
 G_e=\frac{m_j-t_e m_i}{1-t_e^2},\qquad z_e=G_e/r_e.
\]
Then \(0\le G_e\le m_j\) and
\(G_e\le f_j+\sum_{a:e\nb a}t_a G_a\).
Indeed, write \(W_{jk}(H)\) for the weight sum of sets with odd
vertices \(j,k\), with \(W_{jj}(H)=W(H)\) as in Section~\ref{sec:static}.
Separating edge sets according to whether they contain \(e\) gives
\(G_e=\sum_k W_{jk}(G-e)f_k/W(G)\).
For \(k\ne j\) remove one used edge \(a\) incident to \(j\),
then drop the restriction excluding \(e\). This gives the claimed
inequality.

Divide by \(r_e\), multiply by \(\pi_e z_e\) and sum. Using
\[
 2\ip{z}{(I-\mathsf{N})z}_\pi
 =\sum_{e,a}\pi_e\mathsf{N}_{ea}(z_e-z_a)^2+
   \sum_e\pi_e(d_e+d_{\bar e})z_e^2
\]
and \(\sum_e z_e f_{\headv(e)}\lesssim\mathcal E\), we obtain
\begin{equation}\label{eq:energy}
 \sum_{e\nb a}(z_e-z_a)^2+\sum_e(d_e+d_{\bar e})z_e^2+
 \sum_{e\nb a}(s_a-t_a)z_ez_a\lesssim\mathcal E.
\end{equation}
It follows that \(\sum_a(s_a-t_a)z_a^2\lesssim\mathcal E\).
Use \(z_a^2\le(z_a-z_e)^2+2z_ez_a\) for a predecessor \(e\),
or \(d_{\bar a}=1\) if there is none.

We also have \(\sum_e(z_e-z_{\bar e})^2\lesssim\mathcal E\).
At a vertex of degree at least three the undirected incidence graph
between incoming and outgoing arcs joined by allowed transitions
is a complete bipartite graph minus a matching, of bounded diameter.
At degree one both orientations are controlled by a deficit.
Along degree-two vertices follow the unique continuation up to a
fixed length \(h\) with \(A s_+^h<1/2\). If another degree is reached,
use the preceding bounds there and follow the reversed chain back.
Otherwise the product of the \(h\) transition probabilities \(1-d_a\)
is at most \(A s_+^h\) by telescoping, so some \(d_a\ge1/(2h)\).
Both orientations there are controlled by \eqref{eq:energy}.
Telescoping differences in both directions costs a bounded factor,
and every term is used only a bounded number of times since \(h\)
and the degrees are bounded. This includes cycles of degree two.

Put \(M_i'=m_i/b_i\), \(D_i'=\sum_{\tail(e)=i}(d_e+d_{\bar e}+s_e-t_e)\).
For an outgoing edge at \(i\),
\[
 m_i-b_i z_e=
 r_{\bar e}(z_{\bar e}-z_e)+d_{\bar e}r_{\bar e}z_e
                      -(s_e-t_e)r_e z_e .
\]
Thus \(\sum_e(M_{\tail(e)}'-z_e)^2\lesssim\mathcal E\), and
\begin{equation}\label{eq:vertexenergy}
 \sum_{\{i,j\}\in E}(M_i'-M_j')^2+\sum_i D_i'(M_i')^2
                      \lesssim\mathcal E.
\end{equation}
For any vector \(a\ge0\) this gives
\[
 \sum_i(W_l a)_i(M_i')^2
   \le2A\sum_j a_j(M_j')^2+O(l^2\|a\|_\infty\mathcal E).
\]
Indeed bound the square at the start by twice that at the end plus
\(2l\) times the sum of squared increments. At each position the
walk weight through a specified arc is bounded by the product of
the two row-sum bounds, reversing the prefix.

Set \(K_0=\sum_{l\ge1}(l+1)^{-5}W_l\) and
\[
 v^0=\sum_{k\ge0}\epsilon^k K_0^k(u+D'),\qquad
 v^1=\sum_{k\ge0}\epsilon^k K_0^k g .
\]
The operator \(K_0\) is bounded on \(\ell^\infty\) and \(\ell^2\).
For nonzero \(f\), the preceding inequality also bounds the growth
under \(K_0\) of
\(\|a\|_\infty+\sum_i a_i(M_i')^2/\mathcal E\) by a fixed factor.
Since \(u_i\le1\) and \(C D_u C\preceq C\) by hypothesis,
\eqref{eq:vertexenergy} bounds this expression for \(u+D'\).
For a sufficiently small fixed \(\epsilon\) we obtain
\(\sum_i v_i^0 m_i^2\lesssim\mathcal E\).
Take \(f=D_{v^0}^{1/2}y\) for a nonnegative unit top eigenvector
of \(D_{v^0}^{1/2} C D_{v^0}^{1/2}\). The last inequality bounds
the square of the top eigenvalue by a constant times that eigenvalue,
giving \eqref{eq:v0}. Finally \(v\ge D'\), \(v\ge\epsilon K_0v\)
and \(s_e\ge s_-\) give \eqref{eq:smooth}.
\end{proof}

\subsection{A fourth-power estimate}

\begin{lemma}\label{lem:fourth}
For the law \(\pi\) on free spins after any pinning and any real fields,
and any law \(\xi\) there,
\[
 \sum_i|\E_\xi\sigma_i-\E_\pi\sigma_i|^4\lesssim D(\xi\Vert\pi).
\]
\end{lemma}
\begin{proof}
We need only field increments \(h\) with \(\|h\|_\infty\le1\).
Extend them by zero at pins. Let \(\Delta m_i\) denote the change
of mean under this increment. In the recursion \eqref{eq:field},
half the absolute difference of two inputs equal to \(y\) gives
an output half difference at most \(f_s(y)\) for \(s\ge t\).
Define by monotone iteration from zero
\[
 y_e=|h_{\headv(e)}|/2+\sum_{a:e\nb a} f_{s_a}(y_a).
\]
These iterates are bounded by \(1/2+\Delta\atanh s_+\).
The two deletion trees have identical real shifts. Induction bounds
the half differences at nonroot vertices by the corresponding \(y_e\),
and \(|\Delta m_i|\le |h_i|+2\sum_{\tail(e)=i}s_e y_e\).
Writing \(z_e=y_e/r_e\), the bounded-interval form of
\eqref{eq:cubic} gives
\[
 z_e\le |h_{\headv(e)}|/(2r_e)+\sum_a\mathsf{N}_{ea} z_a(1-cz_a^2),
 \qquad 0\le cz_a^2\le1.
\]
Multiply by \(2\pi_e z_e\), sum, and use
\(2z_e z_a(1-cz_a^2)\le z_e^2+z_a^2(1-cz_a^2)^2\).
The two substochastic bounds give
\[
 \sum_e\pi_e z_e^4\lesssim \sum_e\pi_e z_e |h_{\headv(e)}|
 \lesssim\left(\sum_e\pi_e z_e^4\right)^{1/4}
          \left(\sum_i|h_i|^{4/3}\right)^{3/4}.
\]
Here \(\pi_e\) denotes the directed-edge weight. The root bound yields
\(\sum_i|\Delta m_i|^4\lesssim\sum_i|h_i|^{4/3}\).
Integrating along \(t h\), \(0\le t\le1\), and applying H\"older gives
\[
 \log\E_\pi e^{h^\top(\sigma-\E_\pi\sigma)}
           \le K\sum_i|h_i|^{4/3}.
\]
Use the entropy variational inequality with
\(h_i=c'(\E_\xi\sigma_i-\E_\pi\sigma_i)^3\). A sufficiently small
\(c'>0\) ensures both \(\|h\|_\infty\le1\) and \(K(c')^{4/3}<c'/2\).
\end{proof}

\subsection{Random observations}

Reveal each site independently with probability \(q_i\in(0,1)\),
obtaining a set \(S\), then draw the revealed values from \(\nu_S\).
Let \(\xi,\pi\) denote the respective conditional laws of \(\nu,\mu\)
on the free sites. Define
\[
 F(q)=\E D(\xi\Vert\pi),\qquad
 z_i=\E_\xi\sigma_i-\E_\pi\sigma_i,\qquad D_i=D(\xi_i\Vert\pi_i),
\]
with \(z_i=D_i=0\) on \(S\). All expectations over records use
the input law for the values. The chain rule gives
\begin{equation}\label{eq:deriv}
 0\le F(q)\le\HH(\nu),\qquad
 -\partial_{q_i}F(q)=\frac{\E D_i}{1-q_i}.
\end{equation}
Indeed forcing an additional observation at a free site reduces
the expected remaining entropy by its marginal relative entropy.
The reference probabilities give \(D_i\le K_1 z_i^2\) for fixed
\(K_1\ge1\), by the binary chi-square bound.

We state the estimate needed to move the \(q_i\)'s. For \(0<a<1/2\)
put \(\rho_i=\min(q_i,a)\). Assume, with fixed \(K\ge2\),
\begin{align}
 W_l\rho&\le K(l+1)^5\rho,\qquad K^{-1}\le\rho_i/\rho_j\le K
                         \quad(i\sim j),\label{eq:rho}\\
 d_e+d_{\bar e}+s_e-t_e&\le K^{m+1}\rho_j
       \quad(q_j<a,\ \dist(j,\tail(e))\le m).\label{eq:deficit}
\end{align}

\begin{proposition}[Observation speed]\label{prop:speed}
For each fixed \(K\) there are \(\eta,c_2>0\) such that, for all
sufficiently small \(a\), under \eqref{eq:rho}--\eqref{eq:deficit},
\begin{equation}\label{eq:speed}
 \E\left[\sum_{q_i<a} q_i(1-40q_i^\eta)D_i+
           c_2a\sum_{q_i\ge a}D_i\right]\le F(q).
\end{equation}
\end{proposition}

The coefficient approaching one at small \(q_i\) will make the time
needed to reach a fixed observation probability \(O(1/q_i)\).
A fixed multiplicative loss there would change the exponent.

\subsection{Integrating the observation bound}

We prove Theorem~\ref{thm:entropy} assuming Proposition~\ref{prop:speed}.
Put \(u_i=1/w_i\). We show for all \(g_i\in[0,1]\) that
\begin{equation}\label{eq:g}
 \HH(\nu)\lesssim\sum_i \frac{A_i(\nu)}{u_i+g_i}+\sum_i g_i^2.
\end{equation}
Take \(v=v^0+v^1\) from Lemma~\ref{lem:smooth}. For \(t\ge1\)
start with \(q_i(1)=\min\{a,\epsilon_0 v_i\}\). In the following
piecewise differential equation a dot denotes \(d/d\log t\).
\begin{equation}\label{eq:schedule}
 \frac{\dot q_i}{1-q_i}=
 \begin{cases}
 q_i(1-40q_i^\eta),&q_i<a,\\
 c_2 a/2,&a\le q_i<1-\beta,\\
 2,&1-\beta\le q_i<1.
 \end{cases}
\end{equation}
We join solutions continuously at the two changes of speed and
write \(F(t)=F(q(t))\).

\paragraph{The initial entropy.}
Along the segment \(q=\lambda q(1)\), \(0\le\lambda\le1\), we have
\(\sum_i v_i^0 D_i\lesssim D(\xi\Vert\pi)\) for every record.
In fact, under arbitrary further fields the conditional covariance
is bounded entrywise by \(C\). Testing on absolute values preserves
the bound \(K D_{1/v^0}\) in quadratic form order. Integrate the
covariance twice and use the variational inequality with field
\(v_i^0 z_i/K\) to obtain \(\sum_i v_i^0 z_i^2\le2K D(\xi\Vert\pi)\).
Also, Lemma~\ref{lem:fourth} gives
\(\sum_i v_i^1 D_i\lesssim\|g\|_2 D(\xi\Vert\pi)^{1/2}\).
By \eqref{eq:deriv}, the decrease along the segment is at most
\(O(\epsilon_0)(\HH(\nu)+\|g\|_2\sqrt{\HH(\nu)})\).
Choose \(\epsilon_0>0\) small, independently of \(a\le1/2\), to get
\begin{equation}\label{eq:start}
 \HH(\nu)\le2F(1)+O(\|g\|_2^2).
\end{equation}

\paragraph{Choice of constants.}
The truncated probability \(\rho_i(t)\) is a nondecreasing function
of \(v_i\), with \(\rho_i(t)/v_i\) nonincreasing. This follows by
order preservation and the decreasing logarithmic growth rate
\((1-q)(1-40q^\eta)\) below \(a\), followed by truncation.
Splitting the sites according to \(v_j\le v_i\) or \(v_j>v_i\) gives
\[
 (W_l\rho)_i\le A\rho_i+\rho_i(W_l v)_i/v_i .
\]
Adjacent ratios are bounded by the ratios for \(v\).
At a site with \(q_j<a\) we have \(v_j\le\rho_j/\epsilon_0\).
Consequently \eqref{eq:smooth} gives \eqref{eq:rho}--\eqref{eq:deficit}
with \(K\) independent of \(\eta,c_2,a,\beta\). We can now fix
\(\eta,c_2\) and then \(a\) in Proposition~\ref{prop:speed},
taking \(a\) small enough that the logarithmic growth rate below
\(a\) is at least \(1/2\). Choose \(\beta\) last.

\paragraph{Sites near full observation.}
Whenever \(q_i\ge1-\beta\), all neighbors \(j\) have \(q_j\ge a\)
if \(\beta\) is sufficiently small. Indeed at the time \(i\) reaches
\(a\) each neighbor has probability at least \(a/K\), so their
arrival times at \(a\) differ by a bounded amount in logarithmic time.
The middle stage takes \(2\log((1-a)/\beta)/(c_2a)\) in that time.

For a free vertex \(i\) with free neighbors \(N_i\), we claim
\[
 D_i\le K_2\left(A_i(\xi,\pi)+
     \E_{\xi_i}D(\xi_{N_i\mid i}\Vert\pi_{N_i\mid i})\right),
\]
where \(A_i(\xi,\pi)\) denotes the conditional entropy loss for
this pair of laws. Write \(d,d_N\) for the respective marginal
total variation distances at \(i,N_i\).
The reference kernel from the neighbors to \(i\) has contraction
coefficient \(\tau\le1-2\delta<1\). Pinsker and the triangle inequality
give \(d\le\sqrt{A_i(\xi,\pi)/2}+\tau d_N\) and
\(d_N\le d+\sqrt{\E_{\xi_i}D(\xi_{N_i\mid i}\Vert\pi_{N_i\mid i})/2}\).
Use \(D_i\le4K_1d^2\) to conclude.

Average the claim for \(q_i\ge1-\beta\). The first term contributes
\((1-q_i)A_i(\nu)\). Expand the second by the chain rule in a fixed
order of all neighbors. The term at \(j\) is its marginal entropy
after additionally revealing \(i\) and all earlier neighbors,
omitting sites already revealed. Averaging these forced reveals
costs at most \(2a^{-\Delta}\) times the unforced expectation.
Indeed let \(B\) consist of \(i\) and the neighbors preceding \(j\).
Given that \(i\) was free, the enlarged record on \(S\cup B\) has
the law of an ordinary record conditioned on \(B\subseteq S\).
The other inclusion indicators are independent of this event, and
the values on the enlarged set have the corresponding marginal
of \(\nu\). Thus the averaged contribution from \(j\), including
the probability that \(i\) was free, is
\[
 (1-q_i)\E[D_j\mid B\subseteq S]
 \le \frac{1-q_i}{\prod_{x\in B}q_x}\E D_j
 \le 2a^{-\Delta}(1-q_i)\E D_j .
\]
Here \(D_j=0\) when \(j\) was already observed. Consequently
\[
 \E D_i\le K_2(1-q_i)
       \left(A_i(\nu)+2a^{-\Delta}\sum_{j\sim i}\E D_j\right).
\]
Taking \(\beta\) still smaller and using bounded degree gives
\[
 2\sum_{q_i\ge1-\beta}\E D_i\le
 2K_2\sum_{q_i\ge1-\beta}(1-q_i) A_i(\nu)
            +\tfrac12 c_2 a\sum_{q_i\ge a}\E D_i.
\]

\paragraph{Integration.}
Combining this bound with \eqref{eq:deriv}, \eqref{eq:speed} and
\eqref{eq:schedule} yields, except at the finitely many changes of speed,
\[
 -(t F(t))'\le 2K_2\sum_{q_i\ge1-\beta}(1-q_i) A_i(\nu).
\]
Let \(T_i\) be the time of arrival at \(1-\beta\).
The first stage takes at most
\[
 \int_{q_i(1)}^a\frac{ds}{s(1-s)(1-40s^\eta)}
       \le \log(a/q_i(1))+O\left(\int_0^a s^{\eta-1}\,ds\right)
\]
in logarithmic time. The middle stage has fixed duration there.
Thus \(T_i\lesssim1/v_i\), and thereafter
\(1-q_i(t)=\beta(T_i/t)^2\).
For each finite graph \(t F(t)\to0\), since the chance any site
is free is \(O_G(t^{-2})\) and the entropy averaged over values
given a set is at most \(\HH(\nu)\).
Integrating gives \(F(1)\le 2K_2\beta\sum_i T_i A_i(\nu)\).
Now \eqref{eq:start} and \(v\ge u+g\) imply \eqref{eq:g}.
Set \(g_i=0\) when \(w_i A_i\le A_i^{2/3}\) and
\(g_i=\min\{1,A_i^{1/3}\}\) otherwise. Since \(A_i\le\log(1/\delta)\),
this proves Theorem~\ref{thm:entropy} subject to Proposition~\ref{prop:speed}.

\section{Entropy lost to an additional observation}\label{sec:observation}

We prove Proposition~\ref{prop:speed}. The difficulty is the leading
coefficient on sites with small \(q_i\). An observation at \(j\)
can account for paths ending at \(j\) in the covariance row of every
other site \(i\). To do so we must compare the mean discrepancy at
\(i\) before and after observing \(j\). We state the path estimate
first and then bound the error in this comparison.

\subsection{A path estimate for a fixed set}

Call \(j\) low if \(q_j<a\) and high otherwise. Put
\(\delta_j=\rho_j^\eta\) for a sufficiently small fixed \(\eta>0\).
Write \(S+j=S\cup\{j\}\), \(S-j=S\setminus\{j\}\).
For a free site define
\[
 M_j(S)=\max_{\sigma_S}|\E_\mu(\sigma_j\mid\sigma_S)|.
\]
It is nondecreasing under enlargement of \(S\) leaving \(j\) free,
by iterated conditional expectation. Let \(C^{S,w}\) be the covariance
after any assignment on \(S\) and addition of a real field \(w\) on
the free sites. The letter \(w\) here denotes a field, independently
of the diagonal bound in Theorem~\ref{thm:entropy}.

For a simple path \(\gamma=(v_0=i,e_1,v_1,\ldots,e_l,v_l=j)\) of
positive length define
\[
 p(\gamma)=\frac{r_{e_l}}{b_i}\prod_{u=1}^l t_{e_u},\qquad
 J(\gamma)=\frac{b_j}{r_{e_l}} .
\]
Thus \(p(\gamma)J(\gamma)=(b_j/b_i)\prod_{e\in \gamma}t_e\).
A free path has all its vertices outside \(S\).

\begin{lemma}[Transfer to the first observed site]\label{lem:transfer}
Assume \eqref{eq:rho}--\eqref{eq:deficit}. Fix \(H_0\ge1,C_0>0\).
Choose \(\eta>0\) sufficiently small as in Section~\ref{sec:paths},
then \(c_0>0\) sufficiently small and finally \(a\) sufficiently small.
Suppose the coefficients \(h_j(S)\) depend only on the set and obey
\begin{equation}\label{eq:h}
 \begin{cases}
 h_j=c_0a &\text{at high sites},\\
 \rho_j/2\le h_j\le H_0\rho_j &\text{at low sites},\\
 h_j\le(1-8\delta_j)\rho_j &\text{at low sites with }M_j(S)\le\delta_j.
 \end{cases}
\end{equation}
For each \(S\) and free root \(i\) there are numbers
\(0\le Q_S(\gamma)\le1\), a family \(\mathcal T_i(S)\) of positive-length
free paths from \(i\), and \(E_i(S)\ge0\), independent of the values
observed and of the additional field, with the following properties.

For \(|w_j|\le C_0\rho_j\), on free sites,
\begin{equation}\label{eq:U}
 0\le C^{S,w}_{ij}\le U_{ij}(S):=
 \sum_{\gamma:i\to j\ {\rm free}} Q_S(\gamma)\prod_{e\in \gamma}t_e ,
 \qquad Q_S(\varnothing)=1 .
\end{equation}
For a positive-length free path with endpoint \(j=j(\gamma)\) put
\(B_S(\gamma)=p(\gamma)Q_S(\gamma)J(\gamma)h_j(S)\). The two required bounds are
\begin{equation}\label{eq:move}
 \sum_{\substack{\gamma\ {\rm free\ from}\ i\\ l\ge1}} B_S(\gamma)
 \le o(\delta_i)+E_i(S)
    +\sum_{\gamma\in\mathcal T_i(S)}B_S(\gamma)(1+\delta_{j(\gamma)}),
\end{equation}
\begin{equation}\label{eq:pay}
 E_i(S)+\sum_{j\in S}
 \sum_{\substack{\gamma\in\mathcal T_i(S-j)\\j(\gamma)=j}}
 \frac{B_{S-j}(\gamma)}{q_j}(1+\delta_j)\le 1 .
\end{equation}
All little-oh estimates are uniform as \(a\downarrow0\).
Moreover
\begin{equation}\label{eq:fieldshift}
 |\E_{\pi^w}\sigma_j-\E_\pi\sigma_j|\lesssim\rho_j^{1/50},
\end{equation}
where \(\pi^w\) is the tilt of the conditional reference law by \(w\).
\end{lemma}

We prove the lemma in Section~\ref{sec:paths}. The factor \(1/q_j\)
in \eqref{eq:pay} is needed when changing the observed set.
The bound by one holds for the sum over all possible first hits.

\subsection{Controlling the error of transfer}

For distinct free \(i,j\), let \(z_i^+\) be the discrepancy after
revealing \(j\) according to \(\xi_j\). Conditional means given
a binary variable are affine in that variable. Hence
\[
 z_i=\E_{\xi_j}z_i^+
      +\frac{\Cov_\pi(\sigma_i,\sigma_j)}{\Var_\pi(\sigma_j)}z_j .
\]
By \cite{DSS} and the lower bound on the conditional variance, for
\(0<\tau\le1\),
\begin{equation}\label{eq:plus}
 z_i^2\le(1+\tau)\E_{\xi_j}(z_i^+)^2+
                        O(\tau^{-1}) C_{ij}^2 z_j^2 .
\end{equation}
In expectations the ratio of the probabilities of \(S\) and \(S+j\)
is \((1-q_j)/q_j\), and the additional value has precisely the
conditional distribution needed for the record on \(S+j\).

Let \(G_{ij}(S)\) sum the weights of free simple paths from \(i\)
to \(j\), including the empty path.
The matrix \(G(S)\) is symmetric, dominates \(U(S)\) entrywise,
and has entries at most \(A\) by the first-hit walk of
Lemma~\ref{lem:loss}. We claim
\begin{equation}\label{eq:error}
 \sum_{i\ne j}\rho_i G_{ji}(S) C_{ij}^2/\delta_i
       \le o(1)\delta_j(1+(G(S)\rho)_j).
\end{equation}
Restrict all sums to free sites. For \(u=\min(\rho_i,\rho_j)\)
and \(C_{ij}\le u^{1/200}\), we have
\(C_{ij}^2/(\delta_i\delta_j)\le u^{1/100-2\eta}=o(1)\).
For the other pairs start at the site with smaller \(\rho\).
The zero-field correlation is the mean there with the other spin
pinned plus. Compare plus and minus pins using \eqref{eq:field}
to depth \(k=\lfloor u^{-1/20}\rfloor\). Changes at depth \(k\)
contribute \(O(k^{-1/2})\) by the proof of Lemma~\ref{lem:distance}.
Earlier hits contribute at most a constant times
\(\sum_{l\le k}W_l(i,j)\), since \(J_e\lesssim t_e\) and
\(|f'_{t_e}|\le t_e\) on the real axis. Thus this sum is
\(\gtrsim u^{1/200}\). By \eqref{eq:rho},
\[
 \max(\rho_i,\rho_j) u^{1/200}\lesssim (k+1)^6u,\qquad
 \max(\rho_i,\rho_j)\le u^{2/3}.
\]
In particular \(C_{ij}\ge\rho_j^{1/100}\) and \(\rho_i\le\rho_j^{2/3}\).
Repeating the depth comparison from \(j\) with
\(k=\lfloor\rho_j^{-1/20}\rfloor\), and using the row sums of \(W_l\),
shows there are \(O(\rho_j^{-1/20-1/100})\) such \(i\).
Their contribution is \(O(\rho_j^{(2/3)(1-\eta)-1/20-1/100})\),
proving \eqref{eq:error}.

Define
\[
 \mathcal Z=\E\sum_i\rho_i\delta_i z_i^2,\qquad
 \mathcal X=\E\sum_i\rho_i\delta_i z_i^2 (G(S)\rho)_i.
\]
Then \(\mathcal X\lesssim\mathcal Z\). The diagonal contributes
at most \(a\mathcal Z\). For the other terms apply \eqref{eq:plus}
with \(\tau=1\), and transfer its first term to \(S'=S+j\).
The factor \(\rho_j(1-q_j)/q_j\) is at most one and
\(\sum_{j\in S'}G_{ij}(S'-j)\le A\). Indeed these paths first hit
\(S'\) at their endpoints, which are mutually exclusive outcomes
of the walk. Thus the first term costs \(O(\mathcal Z)\). By symmetry
of \(G\), \(\delta_i\le1/\delta_i\) and \eqref{eq:error}, the second
costs \(o(1)(\mathcal Z+\mathcal X)\), which can be absorbed.

\subsection{The leading coefficient}

Assume \(h_i(S)\) is nondecreasing while \(i\) remains free and
satisfies \eqref{eq:h}. We obtain
\begin{equation}\label{eq:rowone}
 \E\sum_i h_i z_i^2\, b_i^{-1}\sum_j U_{ij}(S)b_j h_j
       \le\E\sum_i(1+3\delta_i) h_i z_i^2 .
\end{equation}
The diagonal coefficient is \(h_i=O(\rho_i)=o(\delta_i)\).
For the other paths apply \eqref{eq:move}. Use \eqref{eq:plus}
with \(\tau=\delta_i\) on the transferred terms. The total error
is \(o(1)\mathcal Z\) by \eqref{eq:error} and
\(\mathcal X\lesssim\mathcal Z\), since \(h_i\asymp\rho_i\),
\(b_j/b_i\asymp1\) and \(U_{ij}\le G_{ij}\).
For the first term of \eqref{eq:plus} write \(S\) for the resulting
set, so the original set was \(S-j\). The new value at \(j\) has
already been averaged with its conditional law under \(\nu\).
Using \(h_i(S-j)\le h_i(S)\) and \(1-q_j\le1\), the contribution
at each resulting record, including the term left at this record,
is bounded by
\[
 (1+\delta_i)h_i(S)z_i^2
 \left[E_i(S)+\sum_{j\in S}
 \sum_{\substack{\gamma\in\mathcal T_i(S-j)\\j(\gamma)=j}}
     \frac{1+\delta_j}{q_j} B_{S-j}(\gamma)\right].
\]
The entire bracket is at most one by \eqref{eq:pay}. The factor
\(1+\delta_i\) from \eqref{eq:plus} and the smaller errors fit in
\(1+3\delta_i\), proving \eqref{eq:rowone}.

Now put \(u_i=h_i z_i\). For any allowable field, even one chosen as
a function of the record,
\begin{equation}\label{eq:quadratic}
 \E[u^\top C^{S,w}u]\le\E\sum_i(1+3\delta_i)h_i z_i^2.
\end{equation}
Indeed use \(2|z_i z_j|\le z_i^2 b_j/b_i+z_j^2 b_i/b_j\)
on the symmetric covariance first, then apply \eqref{eq:U} and
\eqref{eq:rowone}. The path bound itself need not be symmetric.

\begin{proof}[Proof of Proposition~\ref{prop:speed}]
Take \(H_0=8K_1\), \(C_0=32K_1+2\) in Lemma~\ref{lem:transfer}.
Use \(h_i=c_0 a\) at high sites. At low sites take
\((1-8\delta_i)\rho_i\) if \(M_i(S)\le\delta_i\), and \(H_0\rho_i\)
otherwise. These coefficients are nondecreasing in the set.
Use \(u_i=h_i z_i\) in the variational lower bound on conditional
relative entropy. Taylor expansion with integral remainder and
\eqref{eq:quadratic} applied to fields \(\lambda u\), \(0\le\lambda\le1\),
give
\[
 \E\left[u^\top\E_\xi\sigma-\log\E_\pi e^{u^\top\sigma}\right]
       \ge\tfrac12\E\sum_i(1-3\delta_i)h_i z_i^2.
\]
At low sites with \(M_i(S)\le\delta_i\) and \(|z_i|\le\delta_i\),
\(D_i\le z_i^2/(2(1-4\delta_i^2))\) since the second derivative
of binary relative entropy in the first mean \(m\) is \(1/(1-m^2)\).
The corresponding term covers \(q_i(1-40\delta_i)D_i\).
At the other low sites with \(M_i(S)>\delta_i\) and at all high
sites use \(D_i\le K_1 z_i^2\), taking \(c_2=c_0/(8K_1)\).

At the remaining low sites with \(|z_i|>\delta_i\) and
\(M_i(S)\le\delta_i\), add \(4K_1\rho_i z_i\) to \(u_i\).
Interpolate along the line segment making these changes simultaneously.
All fields satisfy the bound \(C_0\rho_i\). By \eqref{eq:fieldshift},
the tilted reference mean differs from its original value at a
changed site by at most \(O(\rho_i^{1/50})\le |z_i|/2\).
Differentiating the variational expression shows that the increase
is at least \(2K_1\rho_i z_i^2\) per changed site.
The resulting test proves \eqref{eq:speed}.
\end{proof}

\section{Paths to the first observed site}\label{sec:paths}

We prove Lemma~\ref{lem:transfer}. Consider a walk from a free
vertex \(i\) with first probabilities \(t_e r_e/b_i\) and subsequent
probabilities \(t_f r_f/r_e\) for \(e\nb f\).
Stop on missing mass, a repeated vertex or a hit of \(S\).
The probability of a specified simple prefix, up to and including
a possible first hit, is \(p(\gamma)\). In order to use this probability
in \eqref{eq:pay} we must account for the factor \(J(\gamma)\), which
can exceed one. We will use part of the probability of walks that
turn away shortly before a hit. The derivative in the field recursion
allows us to remove just this part from the weight of continuing paths.

\subsection{A test near the end of a path}

Choose a constant
\(D>\max\{K,\Delta,A,2A/s_-,1/(1-s_+),2\}\) and positive \(c,\eta\)
with
\[
 200c\log D<1/1000,\qquad 20\eta<c\log(1/s_+),\qquad
 \eta<10^{-5}.
\]
For each site set
\[
 \tau_j=\lfloor c\log(1/\rho_j)\rfloor,\qquad
 L_j=10\tau_j,\qquad K_j=\lfloor\rho_j^{-1/20}\rfloor .
\]
The interval before a turn has length \(\tau_j\). The terminal
segment is ten times as long. Both lengths grow logarithmically,
whereas the truncation depth \(K_j\) grows as a power of \(1/\rho_j\).
Thus \(L_j=o(K_j)\).
Next fix \(0<c_0\le1/(4A)\) to reserve half the mass of a direct
hit at a high site. Finally take \(a\) small enough that for every \(j\),
\(\tau_j\ge2\), \(60\tau_j<K_j\), \(D^{200\tau_j}\le\rho_j^{-1/1000}\)
and \(s_+^{\tau_j}\le\delta_j^{20}\).

Each scale below is asymptotically smaller than the next, uniformly
in \(j\) as \(a\downarrow0\).
\[
\begin{array}{@{}cccccc@{}}
 \rho_j & \rho_j^{1/5} & K_j^{-1/2} & \rho_j^{1/50}
        & \rho_j^{1/200} & \delta_j=\rho_j^\eta \\[2pt]
 \text{\footnotesize capped rate} & \text{\footnotesize stopping test}
 & \text{\footnotesize depth error} & \text{\footnotesize mean error}
 & \text{\footnotesize correlation cutoff} & \text{\footnotesize reserve}
\end{array}
\]
Since \(K_j^{-1/2}\asymp\rho_j^{1/40}\), both the stopping threshold
and the depth error remain \(O(\rho_j^{1/50})\) after multiplication
by \(D^{200\tau_j}\) and logarithmic factors. The cutoff in
\eqref{eq:error} uses the smaller endpoint value of \(\rho\).

For a free path ending at a low \(j\) with \(l>L_j\), let \(m=l-L_j\).
Given the history up to \(v_m\), let \(d(\gamma,S)\) be the probability
that the walk stops within the next \(K_j\) steps, with all possible
continuations included. Say that the path passes the test if
\begin{equation}\label{eq:test}
                    d(\gamma,S)\le\rho_j^{1/5}.
\end{equation}
This test always refers to the walk just defined, before the extra
stopping rule below.

If the test passes, no non-backtracking continuation of length at
most \(60\tau_j\) from that history can revisit a vertex, including
the earlier history, or hit \(S\). Indeed the walk may first propose
an edge with probability \(s_f r_f/r_e\), accepting it with probability
\(t_f/s_f\) and stopping on rejection. Each allowed proposal has
probability at least \(D^{-2}\). A forbidden continuation would
give stopping probability at least \(D^{-120\tau_j}>\rho_j^{1/5}\),
including earlier rejections. This also rules out two branches
that separate and rejoin whenever the common prefix from \(m\) and
the two branches together have length at most \(60\tau_j\). Follow
one branch to their first meeting and the other backwards to their
point of separation. In this
neighborhood \eqref{eq:deficit} gives
\begin{equation}\label{eq:regular}
 1-t_e/s_e=O(\rho_j^{9/10}),\qquad d_e+d_{\bar e}=O(\rho_j^{9/10}),
\end{equation}
since the distance to \(j\) is at most \(70\tau_j+1\).

\subsection{Conditional means along a terminal segment}

First, for arbitrary \(S\) and arbitrary assignments, truncate
\eqref{eq:field} at depth \(K_j\) from a free \(j\).
The proof of Lemma~\ref{lem:distance} bounds the effect of arbitrary
changes beyond that depth by \(O(K_j^{-1/2})\), also for effective
fields after one bounded step. Propagating changes within the
truncation by \(|f'_{t_e}|\le t_e\) gives
\[
 |\E_{\pi^w}\sigma_j-\E_\pi\sigma_j|
 \lesssim K_j^{-1/2}+\sum_{l\le K_j}(W_l|w|)_j
 \lesssim K_j^{-1/2}+(K_j+1)^6\rho_j
 \lesssim \rho_j^{1/50}.
\]
This proves \eqref{eq:fieldshift}.

Suppose now that \eqref{eq:test} holds. We claim that
\begin{equation}\label{eq:tip}
 M_j(S)\le\delta_j,\qquad
 \left|m_k-\sigma_j\prod_{u=k+1}^l t_{e_u}\right|
            \lesssim\rho_j^{1/50}\quad(m<k<l).
\end{equation}
In the second assertion \(j\) is additionally pinned, the fields
\(w\) are allowed, and \(m_k\) is the child magnetization at the
tree vertex indexed by the prefix through \(v_k\) in the recursion
from \(i\). Use fixed deletion orders throughout.

Consider the segment \(v_m,\ldots,v_l\). From \(v_u\), \(m<u\le l\),
take a non-backtracking branch off this segment, excluding the
two segment edges there, or just the preceding edge at \(j\).
Stop on the first visit to \(S\), a repeat within the branch, a
return to the segment, or a hit of the earlier prefix. For each \(u\)
the total product weight of branches stopping within
\(\lfloor K_j/2\rfloor\) steps is
\begin{equation}\label{eq:branch}
                   O(D^{4L_j}\rho_j^{1/5}).
\end{equation}
To prove this, first follow the segment from \(m\) to \(u\), with
probability at least \(D^{-2L_j}\) by \eqref{eq:regular}. The branch
prefixes up to the indicated first hits are disjoint events, with
conditional probabilities comparable to their product weights.
A hit of a later segment vertex need not stop the original walk
immediately. In that case follow the segment backwards to \(v_u\).
The first reversed edge is allowed, since otherwise the branch
would already have met the segment or would have begun along it.
With probability at least \(D^{-2L_j}\) the walk now stops by the
return to \(v_u\), still within \(K_j\) steps of \(m\).
More explicitly, let \(\mathcal B_u\) denote these first-hit
prefixes and \(f(\omega)\) the final edge of \(\omega\).
Conditionally on arrival along the segment, each prefix has
probability \(t(\omega)r_{f(\omega)}/r_{e_u}\), where
\(t(\omega)=\prod_{e\in\omega}t_e\). Thus
\[
 d(\gamma,S)\ge D^{-4L_j}\sum_{\omega\in\mathcal B_u}
                  t(\omega)\frac{r_{f(\omega)}}{r_{e_u}}
       \ge A^{-1}D^{-4L_j}\sum_{\omega\in\mathcal B_u}t(\omega).
\]
This proves \eqref{eq:branch} without a lower bound on the branch
weights.

In the recursion from \(v_k\) to the added pin \(j\), remove these
branches and all additional fields. At an early stopping edge the
incoming message can change by at most \(2\atanh t_e\lesssim t_e\).
An edge to a previously deleted vertex contributes a fixed shift
of magnitude \(J_e\) and is counted as a terminal edge, including
a parallel edge back to the parent. A hit of a future segment
vertex can be truncated even if its subtree continues, since the
message through that edge is bounded by \(J_e\). Propagating to
the branch origin multiplies these bounds by at most the product
of the preceding \(t\)'s. Once the terminal messages and fields
are set to zero, the remaining side subtrees send zero by induction.
For branches reaching depth
\(\lfloor K_j/2\rfloor\) first, the total effect at a given branch
origin is \(O(K_j^{-1/2})\) by the same contraction as above.
For field increments at that origin and in its branches, use
\eqref{eq:rho} and \(\rho_{v_u}\le K^{L_j}\rho_j\). The total error
over the segment is at most
\[
 O\left((1+L_j)\left[D^{4L_j}\rho_j^{1/5}
            +K_j^{-1/2}+K_j^6 K^{L_j}\rho_j\right]\right)
        =O(\rho_j^{1/50}).
\]
The remaining single path transmits the pinned spin times the product
of its weights. This proves the second part of \eqref{eq:tip}.
For the first, leave \(j\) free and root the recursion there,
traversing the segment in reverse. The same branch estimate applies,
as it stops on every return to the segment. Beyond \(v_m\) impose
arbitrary boundary data. The last contribution is \(O(s_+^{L_j})\)
by propagation along the segment. The two errors sum to at most
\(\delta_j\), uniformly in the assignments.

\subsection{An extra stopping rule}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,font=\small]
 \draw[ink!80,line width=.7pt] (1,0) -- (78,0);
 \draw[teal,line width=1.5pt] (44,0) -- (78,0);
 \draw[ink,line width=.85pt,dashed] (78,0) -- (111,0);
 \draw[ochre,line width=1.1pt,->] (78,0) -- (91,10) -- (113,10);
 \foreach \x in {1,21,44,54,64,78,94}
    \fill[ink] (\x,0) circle (.94mm);
 \fill[ochre] (91,10) circle (1mm);
 \filldraw[draw=ink,fill=white,line width=.75pt] (109.5,-1.5) rectangle (112.5,1.5);
 \node[below] at (1,-1) {\(i\)};
 \node[below] at (21,-1) {\(v_m\)};
 \node[below] at (44,-1) {\(v_{k-\tau_j}\)};
 \node[below] at (78,-1) {\(v_k\)};
 \node[below] at (111,-1) {\(j\in S\)};
 \node[above,text=teal] at (61,1) {\(\tau_j\) edges};
 \node[above,anchor=south west,text=ochre,inner sep=1pt] at (93,11.5) {actual turn};
 \node[font=\footnotesize] at (96,-5) {\(l-k\le \tau_j\)};
 \draw[ink!70] (21,-8) -- (21,-10) -- (111,-10) -- (111,-8);
 \node[fill=white,inner sep=2pt] at (66,-10) {\(L_j=10\tau_j\)};
\end{tikzpicture}
\caption{The terminal segment in the extra stopping rule.
The dashed continuation leads to the pin \(j\). A turn away from
it triggers a coin toss. The product of derivative
factors on the thick segment is at most the probability of surviving
that toss.}
\label{fig:turn}
\end{figure}

Fix \(S\). For each low \(j\in S\) consider all simple paths
from \(i\) to \(j\) of length \(l>L_j\) that are free for \(S-j\)
and pass \eqref{eq:test} for \(S-j\). In particular a candidate
need not belong to the transfer family defined below.
If the actual walk has followed its prefix through \(v_k\), where
\(1\le l-k\le \tau_j\), and now takes a real edge other than
\(e_{k+1}\), stop with extra probability
\begin{equation}\label{eq:extra}
             \alpha=(1-\delta_j^2)\prod_{u=k+1}^l t_{e_u}^2.
\end{equation}
Figure~\ref{fig:turn} shows such a turn. Toss the coin after choosing
the edge and before testing
for a pin or a revisit. Missing mass still stops the walk.
The rule depends only on the current prefix, the next edge and \(S\).
A candidate continuation specifies the whole path used in
\eqref{eq:extra}, independently of future steps of the walk.

\paragraph{Disjoint intervals.}
Associate to each such toss the \(\tau_j\) edges immediately preceding
the turn, including the edge entering \(v_k\). The intervals of two
distinct tosses cannot intersect, even for two candidate continuations
at the same turn. To see this, use the candidate with the larger
radius \(\tau\). The turn positions would differ by at most \(\tau\).
Both can be reached from position \(m\) of this candidate along
the actual history, since its own turn is at least \(9\tau\) steps
after \(m\). Following the other candidate at its turn reaches
its pin within \(13\tau\) steps from \(m\). If the pins differ this
contradicts the no-hit consequence of \eqref{eq:test} for the larger
candidate. If the pins coincide, the two routes differ, because
the actual walk left the earlier candidate at its turn, or because
the two continuations at one turn are distinct. After their first
separation, go forward on one route to a meeting and reverse the
other route to obtain a revisit within \(26\tau\) steps. A return to
the old history already gives a contradiction. These possibilities
exhaust the overlaps. In particular every extra stop has a unique
associated candidate.

For any free prefix let \(Q_S(\gamma)\) be the product of \(1-\alpha\)
over its tosses, with value one on the empty path. This is a survival
factor and is nonincreasing on extension. We also use it up to a
first hit, including the final step. Differentiating \eqref{eq:field}
along a free path multiplies its product weight by the root factor
\(1-m_0^2\) and the factors
\[
            \frac{1-m_u^2}{1-t_{e_u}^2m_u^2}\quad(1\le u\le l)
\]
at child vertices, with each \(m_u\) determined by that prefix.
All factors lie in \([0,1]\).
For a toss at \(k\) the product on its preceding interval is at most
\(1-\alpha\). Indeed \eqref{eq:tip} applied with \(S-j\) and the
additional pin \(j\) approximates these child magnetizations.
With \(w_*=\prod_{u=k+1}^l t_{e_u}\), their main terms telescope to
\[
             \frac{1-w_*^2}
                 {1-w_*^2\prod_{u=k-\tau_j+1}^{k}t_{e_u}^2}.
\]
The last product is at most \(\delta_j^{40}\),
\(w_*^2\ge D^{-4\tau_j}\) by \eqref{eq:regular}, and the perturbation
is \(O(\tau_j\rho_j^{1/50})=o(\delta_j^2 w_*^2)\), since denominators
are bounded away from zero. This gives the asserted loss.
The intervals are disjoint, so the product of all derivative factors
is at most \(Q_S(\gamma)\). Summing the derivatives with respect to the
field at the target gives \eqref{eq:U}.

\subsection{Which paths to transfer}

Transfer every positive-length free path with high endpoint.
For a low endpoint \(j\), first exclude paths for which some
\(0\le k<l\) satisfies
\begin{equation}\label{eq:exclude}
       \rho_j\le\rho_{v_k}^2,\qquad
       l-k\le 4\rho_{v_k}^{-1/4}+\tau_j .
\end{equation}
Of the remaining paths transfer exactly those with \(l>L_j\)
passing \eqref{eq:test}. This defines \(\mathcal T_i(S)\).

Fix \(S\) and consider an incoming term in \eqref{eq:pay}, indexed
by \(\gamma\in\mathcal T_i(S-j)\) ending at \(j\in S\).
It first hits \(S\) at \(j\). We have
\begin{equation}\label{eq:survive}
           p(\gamma)Q_{S-j}(\gamma)\le p(\gamma)Q_S(\gamma)=:p_* .
\end{equation}
For candidates aimed at other pins, removing \(j\) can only make
the test easier to pass, by coupling the original walks up to a
possible hit of \(j\). A new toss in \(S\) aimed at \(j\) itself
would require a low \(j\) and a turn away from a short route to
\(j\) on a path that later reaches \(j\). If the turn occurs at or
after \(m\), the two routes contradict the no-revisit property for
\(\gamma\) in \(S-j\). If it occurs before \(m\), follow \(\gamma\) from \(m\)
to the meeting with that route and reverse the route toward the
turn, removing any common terminal segment first. In at most
\(L_j+\tau_j\) steps this revisits the history. More explicitly, if
the routes have already merged before \(m\), the short route would
have length greater than \(L_j\). Otherwise the last merge is after
\(m\) and the reversal uses a different incoming edge there.
This proves \eqref{eq:survive}, also when the last edge triggers
a toss.

The probability of the direct first hit with this history is \(p_*\).
For a high endpoint, \(J(\gamma)=b_j/r_{e_l}\le A\), \(q_j\ge a\)
and \(\delta_j\le1\). Our choice of \(c_0\) gives
\(J(\gamma)c_0 a(1+\delta_j)/q_j\le1/2\), so half of \(p_*\) suffices.
For a low endpoint assign also the probabilities of extra stops
aimed at this candidate during its last \(\tau_j\) steps. These events
are disjoint across candidates, by uniqueness of the toss. Since
the survival factor up to each turn is at least its final value,
their total probability is at least
\begin{equation}\label{eq:turnsum}
 \frac{p_*(1-\delta_j^2)}{r_{e_l}}
 \sum_{k=l-\tau_j}^{l-1}
 \left(\sum_{\substack{f:e_k\nb f\\ f\ne e_{k+1}}}t_f r_f\right)
                       \prod_{u=k+1}^l t_{e_u}.
\end{equation}
Indeed divide the probability of a turn times \eqref{eq:extra}
by the probability of the specified continuation, using the
telescoping transition probabilities.

In the sum replace \(t\) by \(s\) using \eqref{eq:regular}. The
parenthesis becomes
\[
 b_{v_k}-x_{\bar e_k}-x_{e_{k+1}}
 =(1-d_{\bar e_{k+1}})r_{\bar e_{k+1}}-s_{e_k}r_{\bar e_k}.
\]
Put \(y_k=r_{\bar e_k}\prod_{u=k}^l s_{e_u}\).
After multiplication by \(\prod_{u=k+1}^l s_{e_u}\), the result is
\(y_{k+1}-y_k-d_{\bar e_{k+1}}y_{k+1}\).
Here \(y_l=x_{\bar e_l}\) and \(y_{l-\tau_j}\le A s_+^{\tau_j+1}\).
The sum is therefore \(x_{\bar e_l}+O(s_+^{\tau_j}+
\tau_j^2\rho_j^{9/10})\), including the replacement error. Since \(b_j=x_{\bar e_l}+(1-d_{e_l})r_{e_l}\),
the direct hit and \eqref{eq:turnsum} together have mass at least
\(p_*J(\gamma)(1-O(\delta_j^2))\). By \eqref{eq:tip}, \eqref{eq:h}
and \eqref{eq:survive} the incoming term needs at most
\(p_*J(\gamma)(1-8\delta_j)(1+\delta_j)\).
We may reserve a fraction \(\delta_j\) of every assigned stopping
event. For a high target the reserved fraction is \(1/2\), and for
a stop with no assigned target all its mass is available.

\subsection{The paths left over}

Write \(B(\gamma)=B_S(\gamma)\) for a free path.
First consider paths excluded by \eqref{eq:exclude}. Associate each
to the first qualifying prefix through \(v_k\). Given a surviving
prefix, the sum of continuation probabilities at any fixed length
is at most one. Put \(u=\rho_{v_k}\). For the first \(4u^{-1/4}\)
steps the endpoint factor is \(O(u^2)\). At an additional distance
\(h>0\) we need \(\rho_j\le\min\{u^2,e^{-h/c}\}\), by the definition
of \(\tau_j\). The extra sum is \(O(u^2\log(2/u))\). Thus the sum of
\((1+\delta_j)B(\gamma)\) associated to this prefix is at most its
survival probability times \(O(u^{7/4})\).
For the empty prefix this is \(o(\delta_i)\). For a nonempty prefix
it is at most \(\delta_{v_k}/2\) times that prefix's own \(B\),
since \(J\asymp1\) and \(h_{v_k}\asymp u\).
Consequently the sum of \(B(\gamma)\) over all paths is at most
\(o(\delta_i)\) plus the sum of \((1+\delta_j)B(\gamma)\) over the
nonexcluded paths. Indeed the enlarged sum on the excluded paths
is at most \(o(\delta_i)+\tfrac12\sum_{\gamma}\delta_j B(\gamma)\), which gives
the assertion by subtraction.

For a remaining low endpoint with \(l\le L_j\), the adjacent ratios
give \(K^{-L_j}\rho_i\le\rho_j\le K^{L_j}\rho_i\), hence
\(\rho_j\le\rho_i^{9/10}\) and \(l=O(\log(1/\rho_i))\).
Their total enlarged weight is \(o(\delta_i)\).
Define \(E_i(S)\) as the sum of the enlarged weights of the remaining
low paths with \(l>L_j\) failing \eqref{eq:test}. This proves
\eqref{eq:move}.

It remains to bound \(E_i(S)\) by the reserved probabilities.
Group its terms by \(u/2<\rho_j\le u\), \(u=a2^{-h}\), \(h\ge0\)
an integer. From a surviving prefix through \(m=l-L_j\) only a
bounded number of suffix lengths are possible in this group.
The requested mass is at most \(O(u)\) times the prefix probability
including survival of all tosses so far. If any such suffix occurs
in the sum, failure of the test implies probability at least
\((u/2)^{1/5}\) of stopping within the next
\(H_u=\lceil2u^{-1/20}\rceil\) steps. Extra stops can only increase
this probability, and survival to \(m\) has imposed no condition
on future randomness. Let \(A_\zeta\) be the event of surviving
through this particular prefix \(\zeta\) of length \(m\), and
\(T\) the stopping step including extra stops. For positive
\(\Prob(A_\zeta)\) the fraction to allocate to each outcome in
\(A_\zeta\cap\{m<T\le m+H_u\}\) is at most
\[
 \frac{O(u)\Prob(A_\zeta)}
      {\Prob(A_\zeta,\ m<T\le m+H_u)}=O(u^{4/5}).
\]
For a given outcome there is just one prefix at each of the
at most \(H_u\) possible positions \(m\). Its total fraction
for this group is \(O(H_u u^{4/5})=O(u^{3/4})\).

For an outcome already assigned to a low endpoint \(j'\) we need
a bound in terms of \(\rho_{j'}\). At the requesting prefix,
\[
             c'\,u^{11/10}\le\rho_{v_m}\le C'\,u^{9/10}
\]
by \eqref{eq:rho} and the distance \(L_j\). The assigned path also
contains that prefix. For a direct hit it has at most \(H_u\)
steps left there. For an extra stop follow the walk to the turn
and then the assigned continuation, using at most \(H_u+\tau_{j'}\)
steps. The upper bound on \(\rho_{v_m}\) implies
\(H_u\le4\rho_{v_m}^{-1/4}\). Since the assigned path was transferred,
it avoided \eqref{eq:exclude} in \(S-j'\), so
\(\rho_{j'}>\rho_{v_m}^2\gtrsim u^{9/4}\).
Summing \(O(u^{3/4})\) only over \(u\lesssim\rho_{j'}^{4/9}\)
uses at most \(O(\rho_{j'}^{1/3})\le\delta_{j'}\).
For a high or unassigned outcome the entire geometric sum is
\(O(a^{3/4})\le1/2\). Thus the reserved fractions suffice.
Total stopping probability is at most one, proving \eqref{eq:pay}.
At an isolated root the positive-length sums vanish. This completes
Lemma~\ref{lem:transfer} and hence Theorem~\ref{thm:entropy}.

\section{Regional variances and the optimal scan}\label{sec:regions}

We prove Theorem~\ref{thm:regions}. Use the notation of
Proposition~\ref{prop:lower}, now for a partition, and let \(Q\) be
the graph on regions from the introduction. Write \(m_j=|R_j|\),
\(E_\partial=\bigcup_j E_j\), \(N(k)=K(1+k)^b\).
We first show why a uniform bound on the number of boundary vertices
per region is useful even when the full covariance norm diverges.

\subsection{Covariance on the boundary}

\begin{lemma}\label{lem:boundary}
If \(|E_j|\le d_\partial\) and each ball of radius \(k\) in \(Q\) contains
at most \(N(k)\) regions, then
\[
 \|C_{E_\partial,E_\partial}\|\lesssim1,\qquad
 0\le\Cov(M_i,M_j)\lesssim \tau^{\dist_Q(i,j)}\sqrt{v_i v_j}
\]
for some fixed \(\tau\in(0,1)\), with \(\tau^\infty=0\).
No lower bound on \(v_j\) is needed.
\end{lemma}
\begin{proof}
For \(f\ge0\) use \(m=Cf,\mathcal E=f^\top C f\) and the edge
quantities \(G_e,z_e\) in Lemma~\ref{lem:smooth}. To avoid confusion
with region sizes we index \(m\) by vertices \(x,y\) in this proof.
Write \(u_x=m_x/b_x\). The proof of \eqref{eq:vertexenergy} gives
\begin{equation}\label{eq:smallenergy}
 \sum_x f_x^2+\sum_e\big[(z_e-u_{\tail(e)})^2+
 (u_{\headv(e)}-u_{\tail(e)})^2+d_e z_e^2\big]\lesssim\mathcal E,
\end{equation}
using \(m_x\ge f_x\) for the first term.

Consider a sequence of nonisolated roots \(x\) with \(m_x>0\).
Suppose for a fixed \(R\) that the part of \eqref{eq:smallenergy}
inside the ball of radius \(4R+10\), counting arcs by their tails,
is \(o(m_x^2)\). Then throughout the ball of radius \(3R+2\) we have
\(u_y=u_x+o(m_x)\), \(z_e=u_x+o(m_x)\), \(d_e=o(1)\) and
\(f_y=o(m_x)\). In particular \(m_y/m_x\) has positive upper and
lower bounds independent of \(R\). Interior leaves are impossible.
As in Lemma~\ref{lem:smooth}, within any \(h\) consecutive forward
steps there must be a branch, where \(A s_+^h<1/2\), provided
these steps are inside the ball.

For all sufficiently large indices the radius-\(R\) ball is a tree.
The larger radius above covers the continuations used below.
To see this
we need to keep track of edges removed in the high-temperature
expansion. Iterating the argument for \(G_e\) for \(l\) steps
without restoring any used undirected edge gives
\begin{align*}
 G_e &\le
 \sum_{\substack{a_0=e\nb\cdots\nb a_l\\
                  \text{distinct undirected edges}}}
       \left(\prod_{i=1}^l t_{a_i}\right)G_{a_l}
 +\sum_{j=0}^{l-1}\sum_{a_0=e\nb\cdots\nb a_j}
       \left(\prod_{i=1}^j t_{a_i}\right)f_{\headv(a_j)} .
\end{align*}
Indeed, on stopping at the source of a term of \(f\), the remaining
even sum is bounded by \(W(G)\). On continuing, the used edge stays
deleted. For the last factor only, restore every deleted edge except
the last to obtain an upper bound. For \(e\) in the radius-\(R\)
ball and \(l\le2R+1\), divide by \(r_e u_x\).
The left side is \(1+o(1)\), the second sum is \(o(1)\), and the
first is at most the total \(\mathsf{N}\)-probability of the indicated
continuations plus \(o(1)\). A cycle in the ball would give a simple
cycle of length \(l\le2R+1\) by a breadth-first tree. Starting with
an arc \(e\) on it and continuing around to that same arc has
probability at least \((s_-/A)^l\), but is excluded from the sum.
This contradiction includes a cycle of two parallel edges.

Suppose now that \(\lambda=\|C_{E_\partial,E_\partial}\|\to\infty\).
Take a nonnegative unit top eigenvector divided by \(\lambda\) as
\(f\), extended by zero. Then
\(\sum_{x\in E_\partial}m_x^2=1\), \(\mathcal E=1/\lambda\).
For \(x\in E_i\) sampled with probabilities \(m_x^2\) and fixed \(k\),
\[
 \E_x\left[m_x^{-2}
 \sum_{\dist_Q(i,j)\le k}\sum_{y\in E_j}m_y^2\right]\le d_\partial N(k),
\]
by counting the possible roots for each \(y\).
For any fixed \(R\), the expected local sum in \eqref{eq:smallenergy}
divided by \(m_x^2\) is \(O_R(1/\lambda)\) by bounded degree.
We can therefore choose roots satisfying the preceding local
conclusions and for which the bracket is at most \(4d_\partial N(k)\).

For \(y\in R_j\) at distance at least \(r\ge1\) from \(E_j\) we have
\begin{equation}\label{eq:far}
                    m_y\lesssim r^{-1/2}\sum_{z\in E_j} m_z .
\end{equation}
Indeed \(\E[\sigma_y\mid\sigma_{E_\partial}]\) depends only on \(E_j\)
and has absolute value \(O(r^{-1/2})\) by spin reversal and
Lemma~\ref{lem:distance}. It is unchanged as a function of the pins
when adding the field \(\epsilon f\). Couple the two laws monotonically.
The chance of a disagreement on \(E_j\) is at most the sum of the
mean changes there divided by two. Divide the resulting expectation
bound by \(\epsilon\) and let \(\epsilon\downarrow0\).

Choose \(k\) first so that \(2^{\lfloor(k-1)/(h+1)\rfloor}>d_\partial N(k)\).
For any \(y\) as in \eqref{eq:far} in one of these regions,
Cauchy--Schwarz gives \(m_y/m_x\lesssim r^{-1/2}d_\partial\sqrt{N(k)}\).
Choose \(r\) large enough to make this smaller than the local
lower bound. Finally take
\(R>k+r+(2r+1)d_\partial N(k)+2\), all before passing to the sequence of roots.
The tree has more than \(d_\partial N(k)\) vertices at depth \(k\). If every
outward path of length \(R\) changes region at least \(k\) times,
extend one path through each such vertex. The \(k\)th changes land
at distinct boundary vertices at depth at least \(k\) in the
radius-\(k\) ball of \(Q\), an impossibility.
Some path thus stays within these regions for all \(R\) steps.
On its first \(R-r\) steps any one of their at most \(d_\partial N(k)\)
boundary vertices covers at most \(2r+1\) path vertices within distance
\(r\), since the corresponding neighborhoods are in the tree.
An uncovered vertex contradicts \eqref{eq:far}. This proves the
uniform norm bound.

For the decay estimate let \(S\) separate nonnegative linear
combinations of spins \(X_0,Y_0\) on opposite sides. Then
\begin{equation}\label{eq:sep}
 \Cov(X_0,Y_0)\le K_2\sum_{z\in S}
             \Cov(X_0,\sigma_z)\Cov(\sigma_z,Y_0).
\end{equation}
The change of \(\E[X_0\mid\sigma_S]\) on flipping \(z\) is twice
the covariance with \(\sigma_z\) given the remaining pins divided
by its conditional variance, hence at most \(O(\Cov(X_0,\sigma_z))\)
by \cite{DSS}. Tilting by \(\epsilon Y_0\) leaves this conditional
function unchanged. Monotone coupling and differentiation as in
\eqref{eq:far} give \eqref{eq:sep}.
For \(l=\dist_Q(i,j)\ge2\) finite, each intermediate layer of
boundaries at distances \(1,\ldots,l-1\) from \(i\) separates the
regions. Choose \(p\ge1\) layers in increasing order and iterate
\eqref{eq:sep}. Summing and allowing extra nonnegative terms gives,
with \(C_\partial=C_{E_\partial,E_\partial}\),
\[
 \binom{l-1}p\Cov(M_i,M_j)\le
 K_2^p\Cov(M_i,\sigma_{E_\partial})\, C_\partial^{p-1}
                       \Cov(\sigma_{E_\partial},M_j).
\]
Each boundary tuple determines its layers. The endpoint vector
norms are bounded by \(\sqrt{K_3 v_i},\sqrt{K_3 v_j}\) for
\(K_3\ge\max(1,\|C_\partial\|)\) by Cauchy--Schwarz.
Take \(p=\lfloor(l-1)/(2+2K_2 K_3)\rfloor\) when positive and use
\(\binom{l-1}p\ge((l-1)/p)^p\). Bounded distances follow by
Cauchy--Schwarz, and distinct components are independent.
\end{proof}

\subsection{A diagonal bound and marginal entropy}

For any function \(f\) with single-site oscillations \(d_x\)
and any pinning of the reference law \(\pi\), set \(d_x=0\) at pins.
We will use
\begin{equation}\label{eq:bounded}
 \log\E_\pi e^{f-\E_\pi f}\le\tfrac14 d^\top C d .
\end{equation}
Indeed tilt \(\pi\) by \(e^{t f}\) for \(0\le t\le1\).
Its conditional half log odds differ by at most \(td_x/2\).
The reference law and the tilt can be coupled between the laws
with additional fields \(\pm t d/2\), by updating all four chains
with common uniforms and taking a stationary limit. The two bounding
kernels are monotone. Thus the change in the mean of \(f\) is
bounded by half the scalar product of \(d\) with the difference
of the bounding magnetizations. Integrating the covariance comparison
along the field segment gives at most \(t d^\top C d/2\).
Integrating in \(t\) proves \eqref{eq:bounded}.

Under the assumptions of Lemma~\ref{lem:boundary} put
\[
 u_x=\begin{cases}1&x\in E_\partial,\\
              \sqrt{m_j}&x\in R_j\setminus E_j.\end{cases}
 \qquad\text{Then}\qquad C\preceq K_0 D_u .
\]
To prove this, first observe that a principal submatrix on any \(m\)
sites has norm \(O(\sqrt m)\). For a unit vector \(f\) there, use
the moment generating bound in Lemma~\ref{lem:fourth} with
\(h=m^{-1/4} f\). Its \(4/3\)-power sum is at most one, and the
moment generating function is at least \(1+h^\top C h/2\) by symmetry.
In particular \(v_j\lesssim m_j^{3/2}\).
Condition on all boundaries. The interiors are independent and
the conditional variance of \(f^\top\sigma\) is
\(O(\sum_j\sqrt{m_j}\|f^{(j)}\|_2^2)\) by \cite{DSS} applied to
absolute values, where \(f^{(j)}\) is the interior restriction.
The conditional mean has oscillation at \(x\in E_j\) at most
\[
           2|f_x|+O(m_j^{1/4}\|f^{(j)}\|_2).
\]
Indeed each interior conditional law has bounded density relative
to its free zero-field law, since only \(O(d_\partial\Delta)\) edges meet
the boundary. Use the free standard deviation and Cauchy--Schwarz.
Apply \eqref{eq:bounded} to small multiples of the conditional mean,
then Lemma~\ref{lem:boundary} and \(|E_j|\le d_\partial\).
The variance decomposition gives the diagonal bound.

For the next argument let \(D_w\succeq C\) be any diagonal bound.
On a marginal \(I\) of the reference law after any pins, denote by
\(D_i^I\) the mean conditional relative entropy at \(i\) given
\(I\setminus\{i\}\), for input \(\xi_I\) relative to \(\pi_I\).
We have
\begin{equation}\label{eq:marginal}
 D(\xi_I\Vert\pi_I)\lesssim\sum_{i\in I}w_i D_i^I,\qquad
 D(\xi_I\Vert\pi_I)\lesssim\sum_{i\in I}(D_i^I)^{2/3}
                  \quad\text{in the absence of pins}.
\end{equation}
Here the first inequality allows pins. We detail the extension.
For a prescribed set \(\Lambda\) of pins, smooth the weights on the
original graph and assign the formal probabilities \eqref{eq:schedule}
to every site. Draw observations only outside \(\Lambda\). In
Lemma~\ref{lem:transfer} use \(\Lambda\cup S\) as the observed set.
Every transfer adds a free site, and in \eqref{eq:pay} the incoming
sum over newly observed sites is bounded by the full sum over
\(\Lambda\cup S\). The same restriction works for the first-hit estimate
following \eqref{eq:error}.
All conditional covariance comparisons use the original \(C\).
The initial estimate with \(g=0\) and the final neighbor estimate
omit the fixed vertices. Their formal probabilities serve only to
verify \eqref{eq:rho}--\eqref{eq:deficit} on the original graph. Integration therefore proves the linear bound on all free
vertices. To pass to \(I\), extend \(\xi_I\) by the reference
conditional law of the other free sites. The entropy is unchanged,
the losses there vanish, and the losses on \(I\) are at most
\(D_i^I\) by the chain rule, reading the added sites before \(i\)
given \(I\setminus\{i\}\). The same extension without pins gives the
second inequality from Theorem~\ref{thm:entropy}.

\subsection{One scan for nested marginals}

\begin{lemma}\label{lem:nested}
Assign integer levels \(L_x\ge1\) with adjacent levels differing
by at most one. Suppose \(C\preceq D_w\) and \(w_x\le B_0\) at both
ends of every edge joining different levels. Put
\[
 Z_0=\sum_x w_x L_x,\qquad p_x=w_x L_x/Z_0,\qquad
 U_a=\sum_x w_x^{-2}e^{-aL_x}.
\]
For some \(a>0\) depending only on the model bounds and \(B_0\),
\(T(p)\lesssim Z_0(1+\sqrt{U_a})\).
\end{lemma}
\begin{proof}
Let \(J=\max_x L_x\), \(S_j=\{x:L_x\le j\}\).
For the law \(\xi\) at time \(t\) put
\[
 H_j=D(\xi_{S_j}\Vert\mu_{S_j}),\quad h_j=H_j-H_{j-1},\quad
 E_j'=\sum_{x\in S_j}w_x L_x D_x^{S_j},\quad H_0=h_{J+1}=0.
\]
The increments \(h_j\) are nonnegative. We claim
\begin{equation}\label{eq:layer}
 E_j'\gtrsim\sum_{l\le j}l h_l,\qquad
 Z_0(H_j(t)-H_j(t+1))\ge c E_j'-K j h_{j+1}.
\end{equation}
For the first inequality condition on \(S_{k-1}\) and use
\eqref{eq:marginal} on \(S_j\setminus S_{k-1}\). Averaging gives
\(H_j-H_{k-1}\lesssim\sum_{x\in S_j\setminus S_{k-1}}w_x D_x^{S_j}\).
Sum over \(1\le k\le j\).

For the second inequality an update outside \(S_j\) leaves its
marginal unchanged. At \(x\in S_j\) let \(N_x\) be the neighbors
outside \(S_j\). Given \(S_j\setminus\{x\}\), the updated spin is
the output of the heat bath applied to the conditional input on
\(N_x\). Applying the same kernel to the reference conditional
law gives the correct reference spin. The kernel contains a common
fair coin with weight \(2\delta\), so contracts relative entropy
by a factor at most \(1-2\delta\) by convexity and data processing.
The conditional input entropy averaged over \(S_j\setminus\{x\}\)
is at most \(D_x^{S_j}+H(S_j\cup N_x)-H_j\) by also reading \(x\),
where \(H(I)=D(\xi_I\Vert\mu_I)\). Thus the decrease is at least
\[
               2\delta D_x^{S_j}-[H(S_j\cup N_x)-H_j].
\]

The sum of the bracketed errors over \(x\in S_j\) is \(O(h_{j+1})\).
Indeed, given \(S_j\), write \(\alpha,\beta\) for the two laws on
the next layer. Each \(N_x\) lies there and its sites have weights
at most \(B_0\). For each nonempty \(N_x\), take an indicator \(g_x\)
attaining the total variation distance \(b_x\) of the two marginals,
with the larger expectation under \(\alpha\). Apply
\eqref{eq:bounded} to \(f=\epsilon\sum_x b_x g_x\) under the pinned
reference law. Its oscillations satisfy
\(d_y\le\epsilon\sum_{x:y\in N_x} b_x\), so
\(d^\top C d\le B_0\Delta^2\epsilon^2\sum_x b_x^2\).
The mean difference is \(\epsilon\sum_x b_x^2\). Taking \(\epsilon\)
small in the entropy variational bound gives
\(\sum_x b_x^2\lesssim D(\alpha\Vert\beta)\).
All atom probabilities in the reference marginals on \(N_x\)
are at least \(\delta^\Delta\), so their relative entropies are
\(O(b_x^2)\). Averaging proves the error bound.
For \(N_x\ne\varnothing\) we have \(w_x L_x\le B_0j\).
Convexity for the random choice of site proves \eqref{eq:layer}.

For \(0\le u\le a\) set
\[
 \Phi_u=\sum_{j=1}^J e^{-uj}h_j=\sum_j b_j(u) H_j,\qquad
 \Psi_u=-\partial_u\Phi_u=\sum_j j e^{-uj}h_j ,
\]
where \(b_j(u)=e^{-uj}-e^{-u(j+1)}\) for \(j<J\) and
\(b_J(u)=e^{-uJ}\). By \eqref{eq:layer},
\(\sum_j b_j(u)E_j'\gtrsim\Psi_u\), whereas
\(\sum_{j<J} b_j(u)j h_{j+1}\le(e^u-1)\Psi_u\).
Choose \(a>0\) small enough to obtain
\begin{equation}\label{eq:Phi}
 Z_0(\Phi_u(t)-\Phi_u(t+1))\ge c_1\sum_j b_j(u)E_j'(t)
                             \ge c_2\Psi_u(t).
\end{equation}
At \(u=a\) the nonlinear bound of \eqref{eq:marginal} and H\"older give
\[
 \Phi_a\lesssim
 \left(\sum_j b_j(a)E_j'\right)^{2/3}
 \left(\sum_x e^{-aL_x}(w_x L_x)^{-2}\right)^{1/3}.
\]
The last sum is at most \(U_a\). By \eqref{eq:Phi}, while positive,
\(\Phi_a^{-1/2}\) increases by at least \(c/(Z_0\sqrt{U_a})\)
per step unless \(\Phi_a\) reaches zero. Thus \(O(1+Z_0\sqrt{U_a})\)
steps suffice for \(\Phi_a\le1/8\).

Now at each step set \(u'=\max\{0,u-c_2/(2Z_0)\}\).
Monotonicity of \(\Psi_u\) in \(u\) and \eqref{eq:Phi} give
\[
 \Phi_{u'}(t)-\Phi_u(t)\le(u-u')\Psi_{u'}(t)
                \le\Phi_{u'}(t)-\Phi_{u'}(t+1).
\]
In \(O(Z_0)\) further steps we have \(\Phi_0=H_J\le1/8\).
Pinsker proves the lemma. The scan itself is fixed throughout.
\end{proof}

\subsection{Proof of Theorem \ref{thm:regions}}

Set \(a_j=m_j^{3/2}\), \(a_\Sigma=\sum_j a_j\),
\(\lambda_j=\log(ea_\Sigma/a_j)\). The variance assumption gives
\(v_j\asymp a_j\), and the diagonal bound \(w_x=K_0u_x\) gives
\(W\le V\lesssim a_\Sigma\asymp W\).
Proposition~\ref{prop:lower} supplies the required lower bound.

Apply Lemma~\ref{lem:nested} with \(B_0=K_0\). After fixing its
constant \(a\), choose \(L\ge\max\{1,1/a\}\) and on each region set
\[
 L_x=L(j)=\left\lceil\min_l
               \{L\lambda_l+\dist_Q(j,l)\}\right\rceil,\qquad x\in R_j.
\]
Across edges the levels differ by at most one, and a change of
level occurs only between boundary vertices. Since
\(\sum_{x\in R_j}w_x^{-2}\lesssim d_\partial+1\), polynomial growth gives
\[
 U_a\lesssim\sum_j e^{-a L(j)}
 \le\sum_l e^{-a L\lambda_l}\sum_j e^{-a\dist_Q(j,l)}
 \lesssim\sum_l a_l/a_\Sigma=1.
\]
Also \(L(j)\le L\lambda_j+1\), hence
\[
 T(p)\lesssim Z_0\lesssim \sum_j a_j\lambda_j
        \asymp\sum_j v_j\log(eW/v_j).
\]
The last comparison uses the additive one in each logarithm and
termwise comparability of the masses. This proves
Theorem~\ref{thm:regions}. The choice of \(L\) here may depend on
the fixed bounds in the theorem.

\paragraph{An example with every edge at the tree threshold.}
Take \(n=4N\), \(1\le k\le\sqrt N\) an integer, and arrange in a
cycle one \(Y(\lfloor N^{5/6}/4\rfloor)\), then \(k\) copies of
\(Y(\lfloor N^{5/6}/(4k^{2/3})\rfloor)\), filling the remainder
with diamonds. There are at least \(N/2\) diamonds and the smaller
large pieces have at least order \(N^{1/2}\) sheets.
At weight \(1/2\) the piece variances are comparable to
\(n^{5/4},n^{5/4}/k,1\), respectively, by Lemma~\ref{lem:piece}
and the two-edge comparison. Theorem~\ref{thm:regions} gives
\(V\asymp n^{5/4}\) and \(\topt\asymp n^{5/4}\log(e k)\).
The first piece gives \(X\gtrsim n^{5/12}\) by its average
susceptibility, and \(X^3\le V\) gives the converse.
Thus \(\theta\asymp n^{-5/8}\) and \(\tu\asymp n^{17/12}\) throughout.

\section{What local susceptibilities determine}\label{sec:discussion}

Theorems~\ref{thm:gain} and~\ref{thm:var} show how much variation
in scan performance remains when one or two global statistics are
known. We finish with a statistic that distinguishes the regional
examples without specifying the partition. Put
\[
 l_x=1+\log^+(V/\chi_x^3),\qquad
 \mathcal L=\sum_x\chi_x l_x.
\]
The power three comes from the crossover \(A_x=\chi_x^{-3}\)
between the terms of \eqref{eq:local}.

\begin{corollary}\label{cor:local}
Under the hypotheses of Theorem~\ref{thm:regions},
\(\topt\asymp\mathcal L\).
\end{corollary}
\begin{proof}
Keep \(a_i,a_\Sigma,\lambda_i\) from the proof of Theorem~\ref{thm:regions}.
Write \(u_i'=\sum_{x\in R_i}\chi_x=\sum_j\Cov(M_i,M_j)\).
By Lemma~\ref{lem:boundary} and polynomial growth,
\[
 \sum_i\lambda_i a_i\lesssim\sum_i\lambda_i u_i'
 \lesssim\sum_{i,j}\tau^{\dist_Q(i,j)}\lambda_i\sqrt{a_i a_j}
 \lesssim\sum_i\lambda_i a_i.
\]
The first inequality uses \(u_i'\ge v_i\). For the last, if
\(a_j\le a_i\) bound the weighted geometric mean by
\(\lambda_i a_i\). Otherwise use
\(\lambda_i=\lambda_j+\log(a_j/a_i)\) and
\(\sup_{r\ge1}r^{-1/2}\log r<\infty\) to bound it by
\(O(\lambda_j a_j)\).
For \(x\in R_i\),
\[
 |l_x-\lambda_i|\le O(1)+3|\log(\chi_x/\sqrt{m_i})|.
\]
When \(\chi_x\le\sqrt{m_i}\), the logarithm times \(\chi_x\)
is \(O(\sqrt{m_i})\). Otherwise it is at most
\(\chi_x^2/\sqrt{m_i}\). For the latter terms use
\(C D_u^{-1} C\preceq K_0 C\) from the diagonal bound of
Section~\ref{sec:regions}, tested on \(\one\).
The total error is \(O(a_\Sigma+V)=O(V)\). Both sums being compared
are at least \(V\), so the conclusion follows from \eqref{eq:regions}.
\end{proof}

\begin{proposition}\label{prop:local}
Under \eqref{eq:nb} alone,
\[
       \topt\lesssim\mathcal L\log(2+\log(2n)).
\]
\end{proposition}
\begin{proof}
Use dyadic \(s=1,2,4,\ldots\) and put
\[
 M_s'=\sum_{l_i\ge s}\chi_i,\qquad Q_0=\sum_s\sqrt{sM_s'},\qquad
 \phi_s=\min\{s^2,\sqrt{Vs/M_s'}\},
\]
taking \(\phi_s=s^2\) for zero mass. Let \(s_i\) be the largest such
power at most \(l_i\), \(b_i=\chi_i\phi_{s_i}\), \(Z_0=\sum_i b_i\),
and \(p_i=b_i/Z_0\). Then \(\phi_s\) is nondecreasing, \(\phi_1=1\),
\[
 Z_0\le\sqrt V Q_0,\qquad
 \sum_s s/\phi_s\le 2+Q_0/\sqrt V.
\]
For the first bound group by \(s_i\), and for the second use
\(s/\phi_s\le1/s+\sqrt{sM_s'/V}\).
In \eqref{eq:local} take \(w_i=\chi_i\). Use the linear bound where
\(s_i\ge s\), and elsewhere use
\(x^{2/3}\le d x+4/(27d^2)\) with \(d=b_i/\phi_s\). Thus
\[
 \HH\lesssim \frac1{\phi_s}\sum_i b_i A_i+
                   \phi_s^2\sum_{s_i<s}\chi_i^{-2}
 \le \frac1{\phi_s}\sum_i b_i A_i+s^4 e^s .
\]
Indeed \(s_i<s\) implies \(l_i<s\), so \(\chi_i^{-2}\le e^s\chi_i/V\).
At \(s=1\) there is no remainder.
Choose fixed \(D\) sufficiently large to absorb the remainder
when \(\HH\ge e^{Ds}\). Since a step decreases entropy by at least
\(\sum_i b_i A_i/Z_0\), the interval from \(e^{2Ds}\) down to
\(e^{Ds}\) costs \(O(1+Z_0s/\phi_s)\) steps. Sum the intervals
meeting the initial range \(O(n)\), then use the linear bound
at \(s=1\) down to \(1/8\). Rounding is absorbed by \(Z_0\ge n\).
As \(Q_0\ge\sqrt V\), this gives \(T(p)\lesssim Q_0^2\).
Finally \(\sum_s sM_s'\asymp\mathcal L\) by a geometric sum, and
\(l_i\le1+2\log n\). Cauchy--Schwarz over the nonempty scales proves
the assertion.
\end{proof}

\paragraph{Open problems.}
For the uniform scan the examples with many copies
require the logarithm in the upper bound of Theorem~\ref{thm:uniform}.
It is open whether \(\tu\gtrsim nX\) always holds.
For the optimal scan it remains to decide whether
\(\topt\asymp\mathcal L\) holds without the partition hypotheses.
This requires both a lower bound that detects the distribution
of susceptibilities in a general graph and control of the cost of
mixing several scales with one fixed scan.

\appendix
\section{Two derivatives of the pressure of a random cover}\label{app:cover}

The comparison of uniform and optimal scans uses two responses to
a field, the largest eigenvalue of the covariance matrix and the
variance in the uniform direction. Both can be recovered up to
constants from a single pressure on random covers. The reason is
that every simple path lifts, while a walk that revisits a base
vertex can remain simple upstairs only if it changes sheets.

Let \(G\) be the graph on which we run the chain. Construct a random
two-sheeted cover \(\pi:H\to G\) by choosing independently one of
the two matchings over each edge, with equal probabilities. Use
the lifted couplings. For site fields \(h\) write
\((\pi^*h)_{\tilde x}=h_{\pi(\tilde x)}\) and define
\[
 \mathcal P(h)=\tfrac12\log\E_H Z_H(\pi^*h),\qquad
 K=\nabla^2\mathcal P(0).
\]
We average over all labeled covers, including disconnected ones.

\begin{proposition}\label{prop:cover}
Under \eqref{eq:nb},
\[
 \|K\|\asymp\kappa,\qquad \one^\top K\one\asymp V,\qquad
 \frac{1}{\ell}\frac{n\|K\|}{\one^\top K\one}
 \lesssim\frac{\tu}{\topt}
 \lesssim\ell\frac{n\|K\|}{\one^\top K\one}.
\]
\end{proposition}
\begin{proof}
Use \(s=\|S_G\|\) as in Section~\ref{sec:static}.
Let \(\widehat{\E}\) denote expectation after reweighting the cover
law proportionally to \(Z_H(0)\), and \(L=\pi^*/\sqrt2\).
Spin symmetry in each cover gives \(K=\widehat{\E}\,L^\top C_H L\).
Every base simple path lifts to a simple path from either starting
sheet. The supersolution in \eqref{eq:nb} lifts as well.
By \eqref{eq:static} applied on \(H\) and on \(G\),
\(\one^\top L^\top C_H L\one\gtrsim\one^\top S_G\one\gtrsim V\).
For the norm, use the same nonnegative unit eigenvector \(u\)
of \(S_G\) as in Section~\ref{sec:static}. On the lifted base paths
of lengths \(l+1\le2s\), the total mass weighted at the endpoints
by \(Lu\) is at least \(s/2\). Their weighted loss sum is \(O(s)\)
by Lemma~\ref{lem:loss} on \(H\). The Jensen argument there gives
\((Lu)^\top C_H(Lu)\gtrsim s\) for every cover. This common test
vector gives the norm lower bound after averaging.

\paragraph{The probability of a simple lift.}
For a fixed base non-backtracking walk choose \(k\) contiguous
intervals of steps, disjoint in edge positions, each containing a
repeated vertex within the interval. Starting at either prescribed
sheet, its lift is simple with probability at most \(\vartheta^k\)
under the reweighted law, for some fixed \(\vartheta<1\).
Indeed, reveal each base matching on its first use. Even given
all other matchings, each of its two choices has probability at least
\(\delta_*=\tfrac12 e^{-4\max_e J_e}\), since changing the matching
changes two edge terms in the lift. This remains true given the
previous reveals. At every new edge arriving at an already visited
base vertex there is at least this probability of a lifted collision.
There are \(d\) such trials, where \(d\) is the cycle rank of the
traversed graph, since first arrivals form a spanning tree.
Each specified interval contains a cycle and uses an edge outside
that tree. A simple lift can use any base edge at most twice.
Thus either a simple lift is impossible or \(k\le2d\), proving the
bound with \(\vartheta=(1-\delta_*)^{1/2}\).
The edgeless case of the proposition is immediate.

\paragraph{Total mass.}
Take \(k\) maximal for each walk of length \(l\).
Of its first \(k+1\) consecutive segments of length
\(j=\lfloor l/(k+1)\rfloor\) at least one is vertex-simple, allowing
empty segments. For a specified such segment, sum the preceding
and following walks freely, reversing the preceding one.
Their masses are at most \(A\) each. Writing
\(a_j=\one^\top S_j\one\) on \(G\), the total weight of walks with
these \(l,k\) is at most \((k+1)A^2 a_j\). Projection of simple
paths from \(H\) to \(G\) and the preceding probability bound give
\[
 \one^\top K\one
 \le\widehat{\E}\,\one^\top L^\top S_H L\one
 \le A^2\sum_{k\ge0}(k+1)^2\vartheta^k\sum_{j\ge0}a_j
 \lesssim V .
\]
The second factor \(k+1\) counts the lengths with the same floor.

\paragraph{Operator norm.}
On directed edges let \(Q_{ef}=\one_{\{e\nb f\}}t_f\) and
\(D_{ee}=\sqrt{t_e r_{\bar e}/r_e}\) with \(D\) diagonal.
Then \(\|D Q D^{-1}\|\le1\). Indeed the transition matrix
\(Q_{ef}r_f/r_e\) is substochastic and the measure
\(t_e r_e r_{\bar e}\) is subinvariant by reversing edges.
Cauchy--Schwarz gives contraction in the corresponding weighted
\(\ell^2\) space, which is the asserted norm bound.

For \(l\ge1\), retain in \(Q^l\) only walks whose next \(l\) steps
from \(\headv(e)\) form a vertex-simple segment. Denote the resulting
matrix by \(U_l\). Removing its last edge \(f\) gives
\[
 \sum_{l\ge1}(U_l)_{ef}\le S_G(\headv(e),\tail(f))t_f,\qquad
 \left\|D\left(\sum_{l\ge1}U_l\right)D^{-1}\right\|\le A^2s .
\]
For the norm, \(D_{ee},t_e/D_{ee}\le\sqrt{At_e}\).
The maps from vertices to incident arcs at either end with factors
\(\sqrt{t_e}\) have norm at most \(\sqrt A\). Entrywise domination
suffices for nonnegative matrices.

Keep the first edge separate. After each subsequent step independently
place a cut with probability \(p=1/(2A^2s)\). For each completed
segment multiply its weight by \(\vartheta\) if it has a repeated
vertex. Leave the final unfinished segment unrestricted.
For every choice of cuts the multiplier bounds the probability
of a simple lift from above. The matrices of one complete segment
and the unfinished tail after averaging over cuts are
\[
 R_0=\sum_{l\ge1}p(1-p)^{l-1}
          \big[\vartheta Q^l+(1-\vartheta)U_l\big],\qquad
 W_0'=\sum_{l\ge0}(1-p)^l Q^l .
\]
Conjugating by \(D\) gives norm bounds \((1+\vartheta)/2\) and
\(1/p\), respectively. With \(I_{xe}=\one_{\{x=\tail(e)\}}t_e\)
and \(O_{fy}=\one_{\{\headv(f)=y\}}\) we have
\(\|I D^{-1}\|,\|D O\|\le A\). Summing over the number of cuts gives
entrywise
\[
 K\le\widehat{\E}\,L^\top S_H L
       \le {\rm Id}+I\left(\sum_{j\ge0}R_0^j\right)W_0' O .
\]
This counts a cut after the last step by an empty tail and a path
of one edge by zero cuts and an empty tail. Its norm is
\(O(1/p)=O(s)\), completing the comparisons. The gain bounds now
follow from Theorem~\ref{thm:scan} applied to the uniform and optimal
scans on \(G\).
\end{proof}

\section{Choosing frequencies from walks}\label{app:walk}

The optimizer of \(L(p)\) uses the exact susceptibilities.
Here we give a choice that requires only walk simulations.
We assume constant-time access to incident edges and the parameters
in \eqref{eq:nb}. We count an exact random choice of a site from
a prepared distribution, an exact heat-bath draw and a walk step
as unit operations. For \eqref{eq:tree} the choice \(r_e=1\)
is available without preprocessing.

\begin{proposition}\label{prop:sample}
With expected preprocessing work \(O(V\ell)\) one can choose a
positive probability vector \(p\) such that, with probability at least
\(1-n^{-5}\),
\[
                  L(p)\lesssim V\ell,\qquad T(p)\lesssim V\ell^2.
\]
Including preprocessing, an exact sample from \(\mu\) can be
obtained in expected work \(O(V\ell^3)\).
\end{proposition}
\begin{proof}
For the walk in Lemma~\ref{lem:loss}, with initial denominator \(A\),
write \(h_l(i)\) for the probability of surviving \(l\) steps
starting from \(i\), \(h_0(i)=1\). Independently simulate
\(\lceil C_0\ell\rceil\) complete walks from each site. Let \(a_i\)
be the first power of two, starting at one, at which the empirical
survival probability is at most \(1/(4A)\). Put \(p_i=a_i/\sum_j a_j\).
Since \(h_n(i)=0\), always \(1\le a_i\le2n\). The expected total work
is \(O(\ell\sum_{i,l}h_l(i))=O(V\ell)\) by \eqref{eq:static} and
the prefix probabilities. Marks can be cleared by walking through
the visited list, and a histogram of the dyadic lengths for each
start costs only \(O(\ell)\) extra operations. The site law can be prepared in linear time
by the alias method. For example, scale probabilities by \(n\),
pair an entry below one with one above one to fill a unit bin,
and subtract the amount used from the larger entry. Remove the
filled bin, reclassify the residual entry and repeat. Unit entries
fill their own bins. Sampling a uniform bin and then its one or
two labels with their indicated proportions realizes the site law.

By Hoeffding's inequality and a union bound, for a large enough
fixed \(C_0\) all tested survival frequencies differ from their means
by at most \(1/(8A)\) with probability at least \(1-n^{-5}\).
On this event
\[
        h_{a_i}(i)\le1/(2A),\qquad
        a_i\le16 A\sum_{l\ge0}h_l(i) .
\]
For the second bound use the preceding dyadic length when it exists.
In particular \(\sum_i a_i\lesssim V\).

Fix these lengths. For any start of a fresh walk and any dyadic
\(m\), the expected number of visits to \(\{i:a_i\le m\}\) is at
most \(2m\). On first reaching the set, survival for another \(m\)
steps has conditional probability at most \(A h_m(i)\le1/2\),
by dropping the history and comparing the first transition.
Count at most \(m\) positions beginning with that visit and repeat
at the next visit beyond these positions. The expected number of
such groups is at most two. As \(S(x,i)\) is bounded by \(A\) times
the probability of visiting \(i\), grouping by \(m/2<a_i\le m\)
gives \(\sum_i C_{xi}/a_i\le\sum_i S(x,i)/a_i\lesssim\ell\).
The matrix \(C D_p^{-1}\) is similar to \(D_p^{-1/2}C D_p^{-1/2}\).
Its maximum row sum bounds \(L(p)\) by \(O(V\ell)\).
Theorem~\ref{thm:scan} proves the mixing bound.

For exact sampling use monotone coupling from the past
\cite{ProppWilson}, with fresh randomness independent of
preprocessing. For fixed \(p\), compose the same random update maps
from all plus and all minus over successively doubled past intervals,
reusing the old maps. Stop at agreement at time zero.
The largest distance between two rows after \(kT(p)\) steps is at
most \(2^{-k}\) by iteration. For the ordered coupling the probability
of disagreement at each site equals the difference of the two plus
probabilities. Hence the chance the endpoints still differ is at
most \(n2^{-k}\). This implies almost sure agreement and expected
work \(O(T(p)\ell)\) including reruns, by summing the doubled lengths
times the probability of reaching them. Initialization and final
comparison of the two configurations can also be done by recording
only touched sites and maintaining a disagreement count.

For a deterministic past length, an independent stationary start
evolved to the present still has law \(\mu\). On coalescence its
output agrees with that from every start, including any longer
history. Letting the length tend to infinity proves exactness for
each \(p\). Even on preprocessing failure we have \(p_i\ge1/(2n^2)\)
and \(L(p)\le2n^3\). The exceptional contribution to expected work
is therefore \(O(n^{-5}n^3\ell^2)\). This proves the stated bound
without conditioning the output on successful preprocessing.
\end{proof}

\end{document}